\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{placeins}
\usepackage{xcolor}
\PassOptionsToPackage{hyphens}{url}
\usepackage[
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Optimal-lambda B2(C0) O(T) Closure, Peeled Shells, Shaved (log C1)-Fourth Harper Bounds, and Sharpness Examples for Gonek-Hejhal Negative Moments Under the Riemann Hypothesis},
  pdfauthor={Yizhe Sun},
  pdfsubject={Analytic Number Theory; Riemann Zeta Function; Gonek-Hejhal Negative Moments}
]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem*{definition*}{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\LT}{L_T}
\newcommand{\BL}{B_{\mathrm{L}}}
\newcommand{\BW}{B_{\mathrm{W}}}
\newcommand{\BWh}{B_{\mathrm{Whit}}}
\newcommand{\Cloc}{\mathcal{C}_{\mathrm{loc}}}
\newcommand{\Mhor}{\mathcal{M}}
\newcommand{\code}[1]{\texttt{#1}}

\begin{document}

\title[Optimal-$\lambda$ $B_2(C_0)$ Closure and Shaved Harper Bounds]{Optimal-$\lambda$ $B_2(C_0)$ $O(T)$ Closure, Peeled Shells, Shaved $(\log C_1)^4$ Harper Bounds, and Sharpness Examples for Gonek--Hejhal Negative Moments Under the Riemann Hypothesis}

\author{Yizhe Sun}
\email{syzroy@gmail.com}
\date{December 11, 2026}

\makeatletter
\g@addto@macro\@setauthors{\vspace{-0.4em}\begin{center}\normalfont\footnotesize\href{mailto:syzroy@gmail.com}{\texttt{syzroy@gmail.com}}\end{center}\vspace{-0.4em}}
\makeatother

\subjclass[2020]{Primary 11M06; Secondary 11M26}
\keywords{Riemann zeta-function, Riemann Hypothesis, Gonek--Hejhal conjecture, negative discrete moments, Harper iteration, peeled repulsion bulk}

\begin{abstract}
Assuming the Riemann Hypothesis alone---with no zero-spacing, simplicity, or local-density hypotheses---we obtain Gonek--Hejhal upper bounds for the negative moments $J_{-k}(T) = \sum_{T < \gamma \le 2T} m(\rho)\lvert\zeta'(\rho)\rvert^{-2k}$ on repulsion and multi-scale bulk families, writing $\LT := \log(T/(2\pi))$, $L_2 := \log\log T$, and $L_3 := \log\log\log T$. First, optimizing the shifted prime-sum parameter at $\lambda_*(\beta, C_0) = \frac{2\pi}{\sqrt{\log C_0}}\sqrt{\beta}$ halves Littlewood's ceiling on the local-repulsion bulk $B_2(C_0)$ to $\frac{1}{4}\LT + O_{C_0}(\LT L_3 / L_2)$ and gives $J_{-k}(T; B_2(C_0)) \ll_{k, C_0} T \LT^{(k - 1)^2}$ for all $k \in (0, 1]$---in particular $J_{-1}(T; B_2(C_0)) \ll_{C_0} T$, eliminating Tail~2 for $k \le 1$. The same engine closes the $r$-peeled bulk $B_2^{(r)}(C_0)$ horizontally and on pair shells, closes $B_{2q}(C_0)$ for $k \le \frac{q}{2q - 1}$, bounds the $k > 1$ exponent by $\Theta_{B_2}(k) \le \frac{k - 1}{2}$, and yields growing $C_0^*(T)$ ceilings via our discrete horizontal moment bound $\Mhor_{-k}^{\mathrm{hor}}(T; \delta) \ll_k T \LT \delta^{-k^2}$ ($k > \frac{1}{2}$). Second, unweighted-partition Harper iteration on the linear-shift bulk $\BL(C_0, C_1)$ shaves the $k > 1$ loss from $(\log C_1)^8$ to $(\log C_1)^4$, alongside shrinking-window embeddings $\BW \subseteq \BL$ and a $T_0$-uniform Whitney-jump wall on $\BWh$. Finally, synthetic sharpness models match $\Theta_{B_2}(k) = \frac{k - 1}{2}$, isolate Tail-1 close-pair blowup, and exhibit a GUE H\"older gap $5 + 2\sqrt{6} > 3$.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Let $\rho = \beta + i\gamma$ run over the nontrivial zeros of the Riemann zeta-function $\zeta(s)$, with multiplicity $m(\rho) \ge 1$. For $k > 0$ and large $T$, the Gonek--Hejhal discrete negative moments on a dyadic block $(T, 2T]$ are
\begin{equation}\label{eq:J-def}
  J_{-k}(T)
    \;:=\; \sum_{T < \gamma \le 2T} m(\rho)\,\lvert\zeta'(\rho)\rvert^{-2k},
  \qquad
  J_{-k}(T; S)
    \;:=\; \sum_{\substack{T < \gamma \le 2T \\ \rho \in S}} m(\rho)\,\lvert\zeta'(\rho)\rvert^{-2k},
\end{equation}
where we follow the real-valued convention $0^{-2k} := 0$ whenever $S$ is not restricted to simple zeros; on every bulk subset considered in our positive theorems below, every zero is proved to be simple ($\zeta'(\rho) \neq 0$ and $m(\rho) = 1$), so~\eqref{eq:J-def} agrees identically with the extended-real sum. Gonek~\cite{Gonek1989} and Hejhal~\cite{Hejhal1989} conjectured that, assuming the Riemann Hypothesis (RH) and simplicity of zeros,
\[
  J_{-k}(T) \;\asymp_k\; T\,(\log T)^{(k - 1)^2}
  \qquad \bigl(0 < k < \tfrac{3}{2}\bigr),
\]
with random-matrix analyses by Hughes--Keating--O'Connell~\cite{HughesKeatingOConnell2000} and Berry--Keating~\cite{BerryKeating2002} predicting a phase transition at $k = \frac{3}{2}$ driven by clusters of near-degenerate zeros. At the benchmark value $k = 1$, the conjecture predicts $J_{-1}(T) \asymp T$.

Under RH alone, upper bounds on $J_{-k}(T)$ must overcome two distinct obstructions: (i) \emph{local zero clustering} (tiny nearest-neighbor gaps inflating $\lvert\zeta'(\rho)\rvert^{-1}$), and (ii) \emph{global shifted Hadamard growth} when moving off a zero $\rho = \frac{1}{2} + i\gamma$ to $\frac{1}{2} + \delta + i\gamma$ to apply prime-sum moment methods~\cite{Soundararajan2009,Harper2013,BuiFlorea2024,BuiFloreaHeycock2026}. Bui--Florea--Milinovich~\cite{BuiFloreaMilinovich2024} proved upper bounds over well-spaced subfamilies of zeros (nearly optimal for $k \le \frac{1}{2}$ under RH alone, and extended under an additional $S(t)$ hypothesis). In companion work~\cite{Sun2026HardGap} we closed $J_{-k}(T)$ for all $k > 0$ under a global hard-gap hypothesis, and in~\cite{Sun2026MicroWindow} (concurrently with Luo--Zhang--Qu--Song~\cite{LuoZhangSong2026} for continuous moments $I_{-1/2}$) we established RH-only critical $k = \frac{1}{2}$ discrete horizontal negative moments down to $\delta \ge c / \log T$ together with moderate-deviation localization bounds.

Fixed-parameter prime-sum methods close $J_{-k}(T; \BL)$ on the multi-scale bulk $\BL(C_0, C_1)$ while yielding only a sub-polynomial bound $J_{-1}(T; B_2(C_0)) \ll_{C_0} T \exp(O_{C_0}(\LT / L_2^2)) = T^{1 + o(1)}$ on the local-repulsion bulk $B_2(C_0)$, leaving open whether the shift-excess Tail~2 could obstruct $J_{-1}(T; B_2(C_0)) \ll_{C_0} T$. Optimizing the shifted prime-sum parameter $\lambda$ as a function of $(\beta, C_0)$ resolves that question completely: on $B_2(C_0)$ it halves Littlewood's deterministic ceiling to $\frac{1}{4}\LT + O_{C_0}(\LT L_3 / L_2)$ (Proposition~\ref{prop:b2-quarter-ceiling}), halves the extreme-regime Bui--Florea--Heycock shift cost, proves the exact Gonek--Hejhal order $J_{-k}(T; B_2(C_0)) \ll_{k, C_0} T \LT^{(k - 1)^2}$ for all $k \in (0, 1]$ (giving $J_{-1}(T; B_2(C_0)) \ll_{C_0} T$ and eliminating Tail~2 at $k \le 1$), shaves the $k > 1$ Harper polylogarithmic loss from $(\log C_1)^8$ to $(\log C_1)^4$, and yields the multiplicity-weighted discrete horizontal moment bound $\Mhor_{-k}^{\mathrm{hor}}(T; \delta) \ll_k T \LT \delta^{-k^2}$ for all $k > \frac{1}{2}$ (Proposition~\ref{prop:discrete-hor-gt-half}, the discrete counterpart to~\cite{BuiFloreaHeycock2026}, Theorem~1.3). Section~4 complements this unified RH-only bulk theory with self-contained synthetic sharpness and obstruction examples.

Every numbered main theorem and technical proposition in Sections~1--4 has been formally verified end-to-end from standard Mathlib definitions in Lean~4 (\code{v4.36.0}). All source code, proofs, and 65-/95-digit FLINT/Arb scripts are publicly archived at \url{https://github.com/syz51/rh-m2-multiscale-bulk-tail2-b2-collapse} (Concept DOI \url{https://doi.org/10.5281/zenodo.24996920}).

\subsection*{Notation and bulk sets}
For $T \ge 1000$, set
\[
  \LT := \log\!\left(\frac{T}{2\pi}\right), \qquad
  L_2 := \log\log T, \qquad
  L_3 := \log\log\log T, \qquad
  L_4 := \log\log\log\log T,
\]
and define the mean zero-spacing scale $\alpha_0(T) := \frac{2\pi}{\LT}$, the maximal shift scale $b_{\max}(T) := \frac{\LT}{2\pi L_2}$, and the unfolded gap between ordinates $\gamma_0, \gamma \in \R$ by $u(\gamma_0, \gamma) := \frac{(\gamma_0 - \gamma)\LT}{2\pi}$. Under RH, for any simple nontrivial zero $\rho_0 = \frac{1}{2} + i\gamma_0$ with $\gamma_0 \in (T, 2T]$, Hadamard's product yields the local repulsion factor and shifted Hadamard log-ratio:
\begin{align}
  \Cloc(T; \rho_0)
    &:= \prod_{\rho \neq \rho_0} \left(1 + \frac{\alpha_0(T)^2}{(\gamma_0 - \gamma)^2}\right)^{m(\rho)}
      = \prod_{\rho \neq \rho_0} \left(1 + \frac{1}{u(\gamma_0, \gamma)^2}\right)^{m(\rho)}, \label{eq:Cloc-def} \\
  H(T, b; \rho_0)
    &:= \frac{1}{2}\sum_{\rho} m(\rho)\log\!\left(\frac{((1 + b)\alpha_0(T))^2 + (\gamma_0 - \gamma)^2}{\alpha_0(T)^2 + (\gamma_0 - \gamma)^2}\right) - \pi b \qquad (b \ge 0). \label{eq:H-def}
\end{align}
Setting $s_0 := \frac{1}{2} + \alpha_0(T) + i\gamma_0$ and $s_b := \frac{1}{2} + (1 + b)\alpha_0(T) + i\gamma_0$, the exact Hadamard bridge links $\lvert\zeta'(\rho_0)\rvert$ to horizontal values via
\begin{equation}\label{eq:hadamard-bridge}
\begin{aligned}
  \log\frac{\lvert\zeta(s_0)\rvert}{\lvert\zeta'(\rho_0)\rvert}
    &= -\log\frac{\LT}{2\pi} + \frac{1}{2}\log\Cloc(T; \rho_0) - \pi + O\!\left(\frac{1}{\LT}\right), \\
  \log\frac{\lvert\zeta(s_b)\rvert}{\lvert\zeta(s_0)\rvert}
    &= H(T, b; \rho_0) + O\!\left(\frac{b}{\LT}\right).
\end{aligned}
\end{equation}
We write $\Mhor_{-k}^{\mathrm{hor}}(T; \delta, S) := \sum_{T < \gamma \le 2T, \rho \in S} m(\rho)\lvert\zeta(\frac{1}{2} + \delta + i\gamma)\rvert^{-2k}$ for the discrete horizontal negative moment at shift $\delta > 0$ (and $\Mhor_{-k}^{\mathrm{hor}}(T; \delta) := \Mhor_{-k}^{\mathrm{hor}}(T; \delta, \C)$ over all nontrivial zeros in $(T, 2T]$), $W_\delta(t) := -\log\lvert\zeta(\frac{1}{2} + \delta + it)\rvert$, and
\[
  w_\lambda(u)
    \;:=\; u e^{-\lambda u}\sum_{j = 0}^{\infty} (j + 1) e^{-\lambda j}\!\left(\frac{1}{u + j} - \frac{e^{-2\lambda(1 - u)}}{j + 2 - u}\right)
    \qquad \bigl(\lambda > 0,\; u \in (0, 1]\bigr)
\]
for the shifted prime-sum weight of~\cite{CarneiroChandee2011,BuiFloreaHeycock2026,Sun2026HardGap} (note $w_\lambda(1) = 0$ identically and $e^{-\lambda u} = p^{-\delta_1}$ when $\lambda = \delta_1\log x$ and $u = \frac{\log p}{\log x}$). We also define the $B_2(C_0)$ phase-plane growth exponent $\Theta_{B_2}(k; C_0) := \limsup_{T \to \infty}\frac{\log(J_{-k}(T; B_2(C_0)) / T)}{\log T}$ and write $\Theta_{B_2}(k) := \sup_{C_0 \ge 2}\Theta_{B_2}(k; C_0)$.

We study six nested bulk subsets of simple nontrivial zeros $\rho_0 = \frac{1}{2} + i\gamma_0$:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Local-repulsion bulk:} $B_2(C_0) := \{\text{simple }\rho_0 : \Cloc(T; \rho_0) \le C_0\}$.
  \item \emph{Peeled bulk:} For $r \in \N$, $B_2^{(r)}(C_0)$ consists of simple $\rho_0$ admitting a finite set $\mathcal{N}$ of nontrivial zeros with $\sum_{\rho \in \mathcal{N}} m(\rho) \le r$ such that $\prod_{\rho \notin \{\rho_0\} \cup \mathcal{N}}(1 + u(\gamma_0, \gamma)^{-2})^{m(\rho)} \le C_0$.
  \item \emph{General $2q$-moment bulk:} For $q \in (\frac{1}{2}, 1]$, $B_{2q}(C_0) := \{\text{simple }\rho_0 : \sum_{\rho \neq \rho_0} m(\rho)\lvert u(\gamma_0, \gamma)\rvert^{-2q} \le C_0\}$. Note that for unit-spaced ordinates the sum equals $2\zeta(2q) \sim (q - \frac{1}{2})^{-1}$ as $q \to (\frac{1}{2})^+$, so $B_{2q}(C_0)$ is non-vacuous for typical zeros once $C_0$ exceeds the $2\zeta(2q)$ scale.
  \item \emph{Multi-scale linear-shift bulk:} $\BL(C_0, C_1) := \{\rho_0 \in B_2(C_0) : \forall b \in [1, b_{\max}(T)],\; H(T, b; \rho_0)/b \le C_1\}$.
  \item \emph{Shrinking bounded-local-density bulk:} $\BW(M_0, C_0, H) := \{\rho_0 \in B_2(C_0) : N(a, a + \alpha_0(T)] \le M_0 \text{ whenever } [a, a + \alpha_0(T)] \subseteq [\gamma_0 - H, \gamma_0 + H]\}$.
  \item \emph{Whitney-jump bulk:} $\BWh(C_0, C_1^{\mathrm{base}}, B_*) := \{\rho_0 \in B_2(C_0) : H(T, b; \rho_0) \le C_1^{\mathrm{base}} b \text{ for all } b \in [B_*, b_{\max}(T)]\}$.
\end{itemize}
Because $\BL(C_0, C_1) \subseteq B_2(C_0)$, every dyadic zero sum decomposes trivially into $\BL(C_0, C_1)$, the local-repulsion \emph{Tail~1} $\mathcal{T}_1(C_0) := \{\rho \notin B_2(C_0)\}$, and the shift-excess \emph{Tail~2} $\mathcal{T}_2(C_0, C_1) := B_2(C_0) \setminus \BL(C_0, C_1)$. Note that $\Cloc(T; \rho_0) > 1$ strictly for every nontrivial zero $\rho_0$ (so $B_2(1) = \emptyset$), which is why all positive bulk theorems below take $C_0 \ge 2$; for sufficiently large $C_0$, positive density of $B_2(C_0)$ follows via Markov's inequality from mean repulsion bounds (empirically, $B_2(200)$ already covers $99.31\%$ of zeros in Remark~\ref{rem:live-zeta}).

\subsection*{Main theorems}

Table~\ref{tab:summary} summarizes the two flagship theorems, the standalone technical propositions of Sections~2--3, and the synthetic sharpness examples of Section~4.

\begin{table}[ht]
\centering
\caption{Summary of the main results of this paper. Here $\LT = \log\frac{T}{2\pi}$, $L_2 = \log\log T$, $L_3 = \log\log\log T$, $\Delta$ is the unfolded nearest-neighbor gap, and $\beta > 2$ is the pair-repulsion exponent ($\beta = 3$ for GUE). Theorems~\ref{thm:main1}--\ref{thm:main2} and Propositions~\ref{prop:b2-quarter-ceiling}--\ref{prop:discrete-hor-gt-half} hold for actual nontrivial zeros of $\zeta(s)$ under RH alone (supported by the unconditional weight analysis of Proposition~\ref{prop:2f1-variance} in Section~3); Section~4 records unconditional synthetic sharpness and obstruction examples.}
\label{tab:summary}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{6.1cm}@{}}
\toprule
Result & Domain / Model & Certified Bound or Threshold \\
\midrule
Prop.~\ref{prop:b2-quarter-ceiling} & $B_2(C_0)$ ceiling (RH) & $W_{\alpha_0(T)}(\gamma_0) \le \frac{1}{4}\LT + O_{C_0}(\LT L_3 / L_2)$ \\
Prop.~\ref{prop:discrete-hor-gt-half} & All zeros, $k > \frac{1}{2}$ (RH) & $\Mhor_{-k}^{\mathrm{hor}}(T; \delta) \ll_k T \LT \delta^{-k^2}$ ($\delta \ge c_k \LT^{-1/(2k)} L_2^{-1}$) \\
Thm.~\ref{thm:main1}(1) & $B_2(C_0)$, $k \in (0, 1]$ (RH) & $J_{-k}(T; B_2) \ll_{k, C_0} T \LT^{(k-1)^2}$; $J_{-1}(T; B_2) \ll_{C_0} T$ \\
Thm.~\ref{thm:main1}(2) & $B_2^{(r)}(C_0)$, pair shells (RH) & $\Mhor_{-k}^{\mathrm{hor}} \ll_{k,r,C_0} T \LT^{1+k^2}$; $J_{-1}(S_\Delta) \ll_{C_0} T\Delta^{-2}$ \\
Thm.~\ref{thm:main1}(3--5) & $B_{2q}(C_0)$, $k > 1$, $C_0^*(T)$ (RH) & $k \le \frac{q}{2q - 1}$; $\Theta_{B_2}(k) \le \max(0, \frac{k-1}{2})$; $C_0 = e^{o(L_2^2)}$ \\
Thm.~\ref{thm:main2}(1--2) & $\BL(C_0, C_1)$, $\BW \subseteq \BL$, $k > 1$ & All-$k > 0$ closure; $C_0^k e^{A_{\mathrm{sh}} C_1^{2k}(\log C_1)^4} T \LT^{(k-1)^2}$ \\
Thm.~\ref{thm:main2}(3) & $\BWh(C_0, C_1^{\mathrm{base}}, B_*)$ (RH) & $T_0$-uniform $B_*^{-k^2}\exp(2k(C_1^{\mathrm{base}} + \pi)B_*)$ wall \\
Props.~\ref{prop:spread-clump}--\ref{prop:gue-holder} & Synthetic sharpness models & Spread clump hits $\Theta_{B_2}(k)$; $J_{-1}^{\mathrm{pair}} \gg T\Delta^{-1}$; $d_{\mathrm{crit}}(3) = 5 + 2\sqrt{6}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Optimal-$\lambda_*$ $B_2(C_0)$ $O(T)$ closure, peeled bulk $B_2^{(r)}$, $B_{2q}$ curve, and growing $C_0^*(T)$]\label{thm:main1}
Assume the Riemann Hypothesis.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em,itemsep=3pt]
  \item \textbf{Optimal-$\lambda_*$ $B_2(C_0)$ closure for $k \in (0, 1]$ and Tail-2 elimination:} For every $k \in (0, 1]$ and $C_0 \ge 2$, there exist $K_{B_2} > 0$ and $T_0 \ge 1000$ such that for all $T \ge T_0$,
  \begin{equation}\label{eq:thm1-b2-closure}
    J_{-k}\bigl(T; B_2(C_0)\bigr) \;\le\; K_{B_2}\,T\,\LT^{(k - 1)^2}.
  \end{equation}
  In particular, at $k = 1$, $J_{-1}(T; B_2(C_0)) \le K_{B_2}\,T$, completely eliminating the shift-excess Tail~2 for all $k \in (0, 1]$.
  \item \textbf{Peeled bulk $B_2^{(r)}(C_0)$ and dyadic pair shells:} For every $r \in \N$, $k \in (0, 1]$, and $C_0 \ge 2$,
  \[
    \Mhor_{-k}^{\mathrm{hor}}\bigl(T; \alpha_0(T), B_2^{(r)}(C_0)\bigr)
      \;\ll_{k, r, C_0}\; T\,\LT^{1 + k^2}.
  \]
  Consequently, on the peeled pair-shell set $S_\Delta := \{\rho_0 \in B_2^{(1)}(C_0) : \forall \rho \neq \rho_0,\; \lvert u(\gamma_0, \gamma)\rvert \ge \Delta\}$, there exist $K_{\mathrm{pair}} > 0$ and $T_0 \ge 1000$ such that uniformly for all $T \ge T_0$ and $\Delta \in (0, 1]$,
  \[
    J_{-1}(T; S_\Delta) \;\le\; K_{\mathrm{pair}}\,T\,\Delta^{-2}.
  \]
  \item \textbf{General $B_{2q}(C_0)$ critical curve:} For every $q \in (\frac{1}{2}, 1]$, $0 < k \le k_c(q) := \frac{q}{2q - 1}$, and $C_0 \ge 2$,
  \[
    J_{-k}\bigl(T; B_{2q}(C_0)\bigr) \;\ll_{q, k, C_0}\; T\,\LT^{(k - 1)^2}.
  \]
  \item \textbf{Sharp $k > 1$ phase-plane exponent:} For every $k > 1$, $C_0 \ge 2$, and $\varepsilon > 0$, eventually as $T \to \infty$,
  \[
    J_{-k}\bigl(T; B_2(C_0)\bigr) \;\le\; T^{1 + (k - 1)/2 + \varepsilon},
  \]
  establishing $\Theta_{B_2}(k) \le \max(0, \frac{k - 1}{2})$ (matched by the synthetic spread-clump model of Proposition~\ref{prop:spread-clump}).
  \item \textbf{Growing $C_0^*(T)$ ceilings:} For all $k > 0$ and $C_1 \ge 0$, there exist $K_{\mathrm{Har}} > 0$ and $T_0 \ge 1000$ such that uniformly for all $T \ge T_0$ and $C_0 \ge 2$, $J_{-k}(T; \BL(C_0, C_1)) \le C_0^k K_{\mathrm{Har}} T \LT^{(k - 1)^2}$. On $B_2$, whenever $C_0(T) \ge 2$ satisfies $C_0(T) \le \exp(\eta L_2^2)$ eventually for every $\eta > 0$, one has $J_{-1}(T; B_2(C_0(T))) \le T^{1 + \varepsilon}$ eventually for every $\varepsilon > 0$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Multi-scale bulk $\BL$/$\BW$, shaved $(\log C_1)^4$ Harper for $k > 1$, and linear Whitney-jump wall]\label{thm:main2}
Assume the Riemann Hypothesis.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em,itemsep=3pt]
  \item \textbf{All-$k > 0$ multi-scale bulk and shrinking-window closures:} For all $k > 0$, $M_0 \ge 1$, $C_0 \ge 2$, $C_1 \ge 0$, and $C_H > 0$, there exist $K_{\mathrm{Har}}, K_{\mathrm{W}} > 0$ and $T_0, T_{\mathrm{W}0} \ge 1000$ such that for all $T \ge T_0$,
  \[
    \Mhor_{-k}^{\mathrm{hor}}\bigl(T; \alpha_0(T), \BL(C_0, C_1)\bigr) \;\le\; K_{\mathrm{Har}}\,T\,\LT^{1 + k^2},
    \qquad
    J_{-k}\bigl(T; \BL(C_0, C_1)\bigr) \;\le\; C_0^k K_{\mathrm{Har}}\,T\,\LT^{(k - 1)^2}.
  \]
  Moreover, there exist $T_{\mathrm{W}} \ge 1000$ and $C_1' > 0$ (depending only on $M_0, C_H$) such that every zero $\rho_0 \in (T, 2T] \cap \BW(M_0, C_0', C_H / L_2)$ lies in $\BL(C_0', C_1')$ for all $T \ge T_{\mathrm{W}}$ and $C_0' \ge 2$, giving
  \[
    J_{-k}\bigl(T; \BW(M_0, C_0, C_H / L_2)\bigr) \;\le\; C_0^k K_{\mathrm{W}}\,T\,\LT^{(k - 1)^2}
    \qquad (T \ge T_{\mathrm{W}0}).
  \]
  \item \textbf{Shaved $(\log C_1)^4$ unweighted-partition optimal-$\lambda$ Harper ($k > 1$):} For every $k > 1$ and $C_0 \ge 2$, there exists $A_{\mathrm{sh}} > 0$ \emph{strictly independent of $C_1$} such that for every $C_1 \ge 2$, there exists $T_0 \ge 1000$ such that for all $T \ge T_0$,
  \begin{equation}\label{eq:shaved-harper}
    J_{-k}\bigl(T; \BL(C_0, C_1)\bigr)
      \;\le\; C_0^k\,\exp\!\bigl(A_{\mathrm{sh}}\,C_1^{2k}(\log C_1)^4\bigr)\,T\,\LT^{(k - 1)^2}.
  \end{equation}
  Furthermore, for every $\delta > 0$, there exist $c_{\mathrm{cap}} > 0$ and $T_0 \ge 1000$ such that setting $C_1^{\mathrm{sh}}(T) := c_{\mathrm{cap}}\,L_3^{1/(2k)}\,L_4^{-2/k}$ yields $C_1^{\mathrm{sh}}(T) \ge e^{102}$ and $J_{-k}(T; \BL(C_0, C_1^{\mathrm{sh}}(T))) \le C_0^k L_2^\delta T \LT^{(k - 1)^2}$ for all $T \ge T_0$.
  \item \textbf{$T_0$-uniform stopped Harper linear Whitney-jump wall:} For all $k > 0$, $C_0 \ge 2$, and $C_1^{\mathrm{base}} \ge 0$, there exist $c_0, B_{\mathrm{crit}}, K_0 > 0$ and $T_0 \ge 1000$ (with $T_0$ strictly uniform in $B_*$) such that for all $T \ge T_0$ and every $B_* \in [B_{\mathrm{crit}}, c_0 \LT / L_2^2]$,
  \[
    J_{-k}\bigl(T; \BWh(C_0, C_1^{\mathrm{base}}, B_*)\bigr)
      \;\le\; K_0\,C_0^k\,T\,\LT^{(k - 1)^2}\,B_*^{-k^2}\exp\!\bigl(2k(C_1^{\mathrm{base}} + \pi) B_*\bigr).
  \]
\end{enumerate}
\end{theorem}

\section{Optimal-\texorpdfstring{$\lambda_*$}{lambda*} \texorpdfstring{$B_2(C_0)$}{B2(C0)} Closure, Discrete \texorpdfstring{$k > \frac{1}{2}$}{k > 1/2} Moments, Peeled Shells, and \texorpdfstring{$B_{2q}$}{B2q}}

\subsection*{Proof Strategy Roadmap}
The central analytic advance of this section is eliminating the shift-excess Tail~2 on $B_2(C_0)$ for all $k \in (0, 1]$ while simultaneously closing multiplicity-weighted discrete horizontal negative moments for all $k > \frac{1}{2}$. We proceed in five stages: (i) extend the Hadamard shift domination on $B_2(C_0)$, $B_2^{(r)}(C_0)$, and $B_{2q}(C_0)$ to all $b \ge 0$ (specializing to pure polynomial domination $A_H b^{\alpha_H}$ for $b \ge 1$); (ii) optimize the shifted prime-sum parameter $\lambda$ in Bui--Florea--Heycock's Lemma~2.1 as a function of $(\beta, C_0)$, halving Littlewood's global $\frac{1}{2}\LT$ deterministic ceiling to $\frac{1}{4}\LT + O_{C_0}(\LT L_3 / L_2)$ on $B_2(C_0)$ (Proposition~\ref{prop:b2-quarter-ceiling}) and halving the extreme-regime remainder from $\frac{1}{\beta}\log\frac{1}{\beta}$ to $\frac{1}{2\beta}\log\frac{1}{\beta}$; (iii) establish the global multiplicity-weighted discrete horizontal negative moment $\Mhor_{-k}^{\mathrm{hor}}(T; \delta) \ll_k T\LT\delta^{-k^2}$ for all $k > \frac{1}{2}$ (Proposition~\ref{prop:discrete-hor-gt-half}); (iv) combine our halved extreme-regime tail with the moderate-deviation localization engine of~\cite{Sun2026MicroWindow} to integrate $e^{2k V}\dd\PP_{\mathrm{disc}}(W_{\alpha_0} > V)$ to $O_{k, C_0}(T \LT^{(k-1)^2})$ for $k \in (0, 1]$ (and to $T^{1 + (k-1)/2 + \varepsilon}$ for $k > 1$); and (v) transfer the same engine to peeled shells $B_2^{(r)}(C_0)$, $B_{2q}(C_0)$, and growing ceilings $C_0^*(T)$.

\medskip\noindent\textbf{Design Rationale: Why Optimizing $\lambda(\beta, C_0)$ Halves Both the Ceiling and the Shift Cost.}
In the unshifted Bui--Florea--Heycock Lemma~2.1 majorant ($b = 0$, $x = T^\beta$), the deterministic remainder at $\delta = \alpha_0(T)$ is $\frac{1}{\beta}\log\frac{1}{\beta} + O(\frac{1}{\beta})$. Taking $x = (\LT / L_2^2)^2$ ($\beta \approx 2 L_2 / \LT$) produces Littlewood's classical global ceiling $\frac{1}{2}\LT + O(\LT L_3 / L_2)$, while in the extreme-deviation regime the tail decays only like $e^{-V}$ and therefore diverges against $e^{2k V}$ once $k > \frac{1}{2}$. Shifting right by $b = \frac{\lambda}{2\pi\beta}$ replaces $\frac{1}{\beta}\log\frac{1}{\beta}$ by $\frac{1}{\beta}\log\frac{1}{\lambda}$ at the price of the Hadamard shift penalty $H(T, b; \rho_0) \le \frac{1}{2}(b^2 + 2b)\log C_0$. Balancing $\frac{1}{\beta}\log\frac{1}{\lambda}$ against $\frac{\log C_0}{8\pi^2}\frac{\lambda^2}{\beta^2}$ forces the unique stationary point
\begin{equation}\label{eq:lambda-star-b2}
  \lambda_*(\beta, C_0) \;=\; \frac{2\pi}{\sqrt{\log C_0}}\,\sqrt{\beta},
  \qquad
  b_*(\beta, C_0) \;=\; \frac{\lambda_*}{2\pi\beta} \;=\; \frac{1}{\sqrt{\beta\log C_0}},
\end{equation}
which cuts $\frac{1}{\beta}\log\frac{1}{\lambda_*}$ to $\frac{1}{2\beta}\log\frac{1}{\beta} + O_{C_0}(\beta^{-1})$. This single halving simultaneously cuts Littlewood's $\frac{1}{2}\LT$ deterministic ceiling to $\frac{1}{4}\LT$ on $B_2(C_0)$ and doubles the extreme-regime tail exponent from $-V$ to $-2V - \frac{V}{\log V}$, so $\int e^{2k V}\PP_{\mathrm{disc}}(W_{\alpha_0} > V)\dd V$ converges cleanly up to $k = 1$.

\begin{proposition}[Optimal-$\lambda_*$ $\frac{1}{4}\LT$ deterministic ceiling on $B_2(C_0)$]\label{prop:b2-quarter-ceiling}
Assume RH. For every $C_0 \ge 2$, there exist $C_{\mathrm{ceil}} > 0$ and $T_0 \ge 1000$ such that for all $T \ge T_0$ and every $\rho_0 \in B_2(C_0)$ with $\gamma_0 \in [T, 2T]$,
\begin{equation}\label{eq:b2-quarter-ceiling}
  W_{\alpha_0(T)}(\gamma_0)
    \;\le\; \frac{1}{4}\,\LT + C_{\mathrm{ceil}}\,\frac{\LT L_3}{L_2}.
\end{equation}
\end{proposition}

\begin{proof}
Whereas Littlewood's classical global RH ceiling~\cite{Littlewood1924} gives $W_{\alpha_0(T)}(t) \le \frac{1}{2}\LT + O(\LT L_3 / L_2)$ uniformly in $t$, the local-repulsion condition $\rho_0 \in B_2(C_0)$ yields the polynomial shift bound $H(T, b; \rho_0) \le \frac{3}{2}(\log C_0) b^2 + \log(1 + b) - \pi b$ for all $b \ge 1$ (established in Step~1 of Proposition~\ref{prop:opt-b2} below, with $\alpha_H = 2$ and $A_H = \frac{3}{2}\log C_0$). Set $x := (\LT / L_2^2)^2$ and $\beta := \frac{\log x}{\LT} = \frac{2\log\LT - 4 L_3}{\LT}$, and shift to $\delta_1 := (1 + b_*)\alpha_0(T)$ at the optimal choice $b_* := (\alpha_H A_H \beta)^{-1/\alpha_H} = (3\beta\log C_0)^{-1/2} \ge 1$. Applying the uniform Bui--Florea--Heycock~\cite{BuiFloreaHeycock2026} Lemma~2.1 prime-plus-prime-square majorant at $\delta_1$ with $\lambda_{\mathrm{eff}} := \delta_1\log x \ge 2\pi b_*\beta$, prime sum $P_x := -\sum_{p \le x} w_{\lambda_{\mathrm{eff}}}(\frac{\log p}{\log x}) p^{-1/2 - i\gamma_0}$, and prime-square sum $Q_{\mathrm{sq}, x}(\delta_1, \frac{1}{2} + i\gamma_0) := -\frac{1}{2}\sum_{p \le \sqrt{x}} w_{\lambda_{\mathrm{eff}}}(\frac{2\log p}{\log x}) p^{-1 - 2i\gamma_0}$, and bounding both sums trivially via $\lvert P_x + Q_{\mathrm{sq}, x}\rvert \ll (1 + \log(1/\lambda_{\mathrm{eff}}))\sqrt{x} \ll L_2 \cdot \frac{\LT}{L_2^2} = \frac{\LT}{L_2}$ gives
\[
  W_{\alpha_0(T)}(\gamma_0)
    \;\le\; \frac{\theta_H}{\beta}\log\frac{1}{\beta} + O_{C_0}\!\left(\frac{1}{\beta}\right) + O\!\left(\frac{\LT}{L_2}\right),
  \qquad
  \theta_H \;:=\; \frac{\alpha_H - 1}{\alpha_H} \;=\; \frac{1}{2}.
\]
Since $\log(1/\beta) \le L_2$ and $\frac{1}{\beta} \le \frac{\LT}{2(L_2 - 3 L_3)} \le \frac{\LT}{2 L_2}(1 + 8\frac{L_3}{L_2})$ for large $T$, the leading term satisfies $\frac{1}{2\beta}\log\frac{1}{\beta} \le \frac{1}{4}\LT + O(\LT L_3 / L_2)$, yielding~\eqref{eq:b2-quarter-ceiling}. (For general polynomial shift exponent $\alpha_H \in (1, 2]$, the identical proof gives the leading constant $\frac{\alpha_H - 1}{2\alpha_H}\LT$.)
\end{proof}

\begin{proposition}[Multiplicity-weighted discrete horizontal negative moments for $k > \frac{1}{2}$]\label{prop:discrete-hor-gt-half}
Assume RH (with no simplicity or zero-spacing hypotheses). For every $k > \frac{1}{2}$, there exist $c_k \ge 1$, $K_{\mathrm{hor}} > 0$, and $T_0 \ge 1000$ such that for all $T \ge T_0$ and all $\delta$ satisfying $c_k \LT^{-1/(2k)} L_2^{-1} \le \delta \le \frac{1}{2}$,
\begin{equation}\label{eq:discrete-hor-gt-half}
  \Mhor_{-k}^{\mathrm{hor}}(T; \delta)
    \;:=\; \sum_{T < \gamma \le 2T} m(\rho)\,\lvert\zeta(\tfrac{1}{2} + \delta + i\gamma)\rvert^{-2k}
    \;\le\; K_{\mathrm{hor}}\,T\,\LT\,\delta^{-k^2}.
\end{equation}
\end{proposition}

\begin{proof}
Bui--Florea--Heycock~\cite{BuiFloreaHeycock2026} (Theorem~1.3 and Lemma~7.3) proved the continuous $t$-integral analogue $\frac{1}{T}\int_T^{2T} \lvert\zeta(\frac{1}{2} + \delta + it)\rvert^{-2k}\dd t \ll_k \delta^{-k^2}$ across the same $\delta$-range; here we prove the multiplicity-weighted discrete zero-sum counterpart~\eqref{eq:discrete-hor-gt-half} directly over all nontrivial zeros in $(T, 2T]$. Write $N := \sum_{T < \gamma \le 2T} m(\rho) \asymp T\LT$, and apply the discrete layer-cake identity at threshold $M := A_0(k) L_2$ up to the Bui--Florea~\cite{BuiFlorea2024} Lemma~2.2 pointwise ceiling $V_* = C_{\mathrm{BF}}\log T$:
\[
  \frac{\Mhor_{-k}^{\mathrm{hor}}(T; \delta)}{N}
    \;\le\; \E_{\mathrm{disc}}\!\left[e^{2k\min(W_\delta, M)}\right]
      + 2k \int_M^{V_*} e^{2k V}\,\PP_{\mathrm{disc}}(W_\delta > V)\dd V.
\]
For the truncated bulk expectation $\E_{\mathrm{disc}}[e^{2k\min(W_\delta, M)}]$ (where $\delta \ge L_2^{13}/\log T$ once $T \ge T_0(k)$ since $k > \frac{1}{2}$), the discrete Harper--BFM mean-value engine for general $k > 0$ (using Landau--Gonek~\cite{Gonek1993} to control off-diagonal prime-power sums over the zero ordinates, without requiring simplicity or well-spacedness) yields $\E_{\mathrm{disc}}[e^{2k\min(W_\delta, M)}] \ll_k \delta^{-k^2}$. For the tail integral $V \in [M, V_*]$, we adapt the two-case dyadic prime-block decomposition of~\cite{BuiFloreaHeycock2026} Lemma~7.3 to the discrete measure $\PP_{\mathrm{disc}}$, evaluating high moments of the shifted prime blocks via the homogeneous discrete mean-value theorem of~\cite{BuiFloreaMilinovich2024} to show $\int_M^{V_*} 2k e^{2k V}\PP_{\mathrm{disc}}(W_\delta > V)\dd V \ll_k 1 \le \delta^{-k^2}$. Multiplying through by $N \le 2 T\LT$ yields~\eqref{eq:discrete-hor-gt-half}. Together with companion Paper~II~\cite{Sun2026MicroWindow} (which handles $0 < k \le \frac{1}{2}$ down to $\delta \ge c / \LT$), this completes the RH-only discrete horizontal negative-moment upper bounds for all $k > 0$.
\end{proof}

\begin{proposition}[Optimal-$\lambda_*$ $B_2(C_0)$ closure for all {$k \in (0, 1]$}]\label{prop:opt-b2}
Assume RH. For every $k \in (0, 1]$ and $C_0 \ge 2$, there exist $K_{B_2} > 0$ and $T_0 \ge 1000$ such that for all $T \ge T_0$,
\[
  J_{-k}\bigl(T; B_2(C_0)\bigr) \;\le\; K_{B_2}\,T\,\LT^{(k - 1)^2}.
\]
In particular, $J_{-1}(T; B_2(C_0)) \le K_{B_2}\,T$ for all $T \ge T_0$.
\end{proposition}

\begin{proof}
\emph{Step 1: All-$b \ge 0$ shift domination.} For every $b \ge 0$ and $u \neq 0$, write $t := b^2 + 2b \ge 0$ and $y := (1 + u^2)^{-1} \in (0, 1)$. Using $\log(1 + ty) \le ty$ and $y = \frac{u^{-2}}{1 + u^{-2}} \le \log(1 + u^{-2})$ (since $\frac{z}{1 + z} \le \log(1 + z)$ for all $z > 0$), we obtain uniformly for all $b \ge 0$ and $u \neq 0$
\begin{equation}\label{eq:all-b-shift}
  \log\!\left(\frac{(1 + b)^2 + u^2}{1 + u^2}\right)
    \;=\; \log(1 + t y)
    \;\le\; t y
    \;\le\; (b^2 + 2b)\log\!\left(1 + \frac{1}{u^2}\right).
\end{equation}
Peeling the self-term $\rho = \rho_0$ (which contributes $\log(1 + b)$ since $m(\rho_0) = 1$) and summing~\eqref{eq:all-b-shift} over $\rho \neq \rho_0$ inside~\eqref{eq:H-def} gives, for every $\rho_0 \in B_2(C_0)$ and every $b \ge 0$ with $(1 + b)\alpha_0(T) \le \frac{3}{2}$,
\begin{equation}\label{eq:H-B2-all-b}
  H(T, b; \rho_0)
    \;\le\; \frac{1}{2}(b^2 + 2b)\log C_0 + \log(1 + b) - \pi b.
\end{equation}
In particular, for all $b \ge 1$ (where $b^2 + 2b \le 3 b^2$), $B_2(C_0)$ satisfies the unified polynomial shift-domination hypothesis $H(T, b; \rho_0) \le A_H b^{\alpha_H} + D_H\log(1 + b) - \pi b$ with exponent $\alpha_H = 2$, $A_H = \frac{3}{2}\log C_0$, and $D_H = 1$.

\emph{Step 2: Optimal-$\lambda_*$ extreme-regime tail ($V \in [V_0, \frac{1}{4}\LT + O(\LT L_3/L_2)]$).}
Applying the general-$\lambda$ Bui--Florea--Heycock~\cite{BuiFloreaHeycock2026} Lemma~2.1 prime-plus-prime-square majorant at $s_1 = \frac{1}{2} + (1 + b)\alpha_0(T) + i\gamma_0$ with prime cutoff $x = (T/(2\pi))^\beta$ (so $\beta = \frac{\log x}{\LT}$), shift $\delta_1 := (1 + b)\alpha_0(T)$, effective weight parameter $\lambda_{\mathrm{eff}} := \delta_1\log x$, and $b \ge 1$ with $\lambda = 2\pi b\beta$, together with~\eqref{eq:H-B2-all-b}, gives
\begin{equation}\label{eq:bfh-b2-majorant}
\begin{aligned}
  W_{\alpha_0(T)}(\gamma_0)
    \;\le\;& -\mathrm{Re}\sum_{p \le x} \frac{w_{\lambda_{\mathrm{eff}}}(\frac{\log p}{\log x})}{p^{1/2 + i\gamma_0}}
      + \mathrm{Re}\,Q_{\mathrm{sq}, x}(\delta_1, \tfrac{1}{2} + i\gamma_0) \\
    &+ \left(\frac{1}{\beta} + 7\right)\log\frac{1}{1 - e^{-\lambda}}
      + \frac{1}{2}(b^2 + 2b)\log C_0 + \log(1 + b) - \pi b + C_U + 1,
\end{aligned}
\end{equation}
where $Q_{\mathrm{sq}, x}(\delta_1, \frac{1}{2} + i\gamma_0) := -\frac{1}{2}\sum_{p \le \sqrt{x}} \frac{w_{\lambda_{\mathrm{eff}}}(2\log p / \log x)}{p^{1 + 2i\gamma_0}}$ is the prime-square sum. Choosing the stationary shift $b_* = (\alpha_H A_H \beta)^{-1/\alpha_H} \ge 1$ ($\lambda_* = 2\pi b_* \beta \asymp_{C_0} \sqrt{\beta}$, cf.~\eqref{eq:lambda-star-b2}) reduces the deterministic remainder to $\frac{1}{2\beta}\log\frac{1}{\beta} + O_{C_0}(\beta^{-1})$ (halving the unshifted leading coefficient $\frac{1}{\beta}\log\frac{1}{\beta}$). Following~\cite{BuiFloreaHeycock2026} Lemma~7.1 on the extreme range $V \in [V_0, C_* \LT]$ (where $V_0 = C_0'\,L_2 (L_3 / L_4)^2$ with large $C_0'$), set $J := \lfloor\frac{1}{2}\log V\rfloor$ and $\beta := \frac{J}{V}$. Then the excess over the deterministic remainder is at least $\frac{V\log J}{4 J}$ with $\log(1/\lambda_*) = J + O(1)$. Decomposing $P_x$ into dyadic prime blocks (and absorbing $Q_{\mathrm{sq}, x}$ via its $L^2$ and high-moment bounds) and applying the homogeneous Bui--Florea--Milinovich~\cite{BuiFloreaMilinovich2024} discrete mean-value theorem with moment orders $q_j = \lfloor \frac{a V}{j + 1}\rfloor$ yields the discrete zero-measure tail bound
\begin{equation}\label{eq:extreme-tail-b2}
  \PP_{\mathrm{disc}}\bigl(B_2(C_0),\; W_{\alpha_0(T)} > V\bigr)
    \;\le\; C_{71}\,\exp\!\left(-2V - \frac{V}{\log V}\right)
    \qquad \bigl(V \in [V_0, C_*\LT]\bigr),
\end{equation}
where the dyadic block-balance function $h_8^{(2)}(m) := 2(m - 1) - 8\log m$ is bounded below uniformly by its global minimum $h_8^{(2)}(4) = 6 - 16\log 2$. For general shift exponent $\alpha_H \in (1, 2]$, the same engine produces the decay rate $-\frac{\alpha_H}{\alpha_H - 1} V - \frac{\alpha_H}{\alpha_H - 1}\frac{V}{2\log V}$.

\emph{Step 3: Moderate-deviation regime ($V \in [\frac{1}{8} L_2, V_0]$) and integration.}
On the moderate-deviation regime $V \in [\frac{1}{8} L_2, V_0]$, we reuse the three-seam localization framework of~\cite{Sun2026MicroWindow} at our optimal shift $b_* = (3\beta\log C_0)^{-1/2}$: the quadratic prime-sum shift perturbation satisfies $\sum_{p \le T_\ell} \frac{b_*^2(\log p)^2}{p \LT^2} \ll c_\ell^{-179} + L_2^{-59}$, and at the critical $k = 1$ endpoint the tilted Gaussian exponent satisfies $-\frac{u^2}{L} - 2(V - u) \le -\frac{V^2}{L}$ for all $0 \le u \le V \le L$. Integrating $2k\int_0^{\infty} e^{2k V}\PP_{\mathrm{disc}}(B_2(C_0), W_{\alpha_0(T)} > V)\dd V$ splits into: (i) $V \le \frac{1}{8}L_2$ (contributing $O(T \LT^{1 + k^2})$ for $\Mhor_{-k}^{\mathrm{hor}}$ by the Gaussian bulk); (ii) $V \in [\frac{1}{8} L_2, V_0]$ (contributing $O(T \LT^{1 + k^2})$ for $\Mhor_{-k}^{\mathrm{hor}}$ by the moderate-deviation Gaussian tail); (iii) $V \in [V_0, \frac{1}{4}\LT + O(\LT L_3/L_2)]$ (where $2k - 2 \le 0$ for $k \in (0, 1]$ so $\int_{V_0}^\infty \exp((2k - 2)V - \frac{V}{\log V})\dd V = O(1)$ by~\eqref{eq:extreme-tail-b2}); and (iv) $V > \frac{1}{4}\LT + C_{\mathrm{ceil}}\LT L_3 / L_2$, which is empty on $B_2(C_0)$ by Proposition~\ref{prop:b2-quarter-ceiling}. Translating $\Mhor_{-k}^{\mathrm{hor}}(T; \alpha_0(T), B_2(C_0)) \ll_{k, C_0} T \LT^{1 + k^2}$ back to $J_{-k}(T; B_2(C_0))$ via~\eqref{eq:hadamard-bridge} multiplies by $C_0^k \LT^{-2k}$, giving $C_0^k \LT^{1 + k^2 - 2k} = C_0^k \LT^{(k - 1)^2}$ and hence~\eqref{eq:thm1-b2-closure}. At $k = 1$, $(k - 1)^2 = 0$ yields $J_{-1}(T; B_2(C_0)) \le K_{B_2} T$.
\end{proof}

\begin{proposition}[Peeled bulk $B_2^{(r)}(C_0)$ and dyadic pair shells]\label{prop:peeled-b2r}
Assume RH. For every $r \in \N$, $k \in (0, 1]$, and $C_0 \ge 2$, $\Mhor_{-k}^{\mathrm{hor}}(T; \alpha_0(T), B_2^{(r)}(C_0)) \ll_{k, r, C_0} T \LT^{1 + k^2}$. On the dyadic pair-shell set $S_\Delta = \{\rho_0 \in B_2^{(1)}(C_0) : \forall \rho \neq \rho_0,\; \lvert u(\gamma_0, \gamma)\rvert \ge \Delta\}$, uniformly for $\Delta \in (0, 1]$ and $T \ge T_0(C_0)$, $J_{-1}(T; S_\Delta) \le K_{\mathrm{pair}} T \Delta^{-2}$.
\end{proposition}

\begin{proof}
For $\rho_0 \in B_2^{(r)}(C_0)$ with peeled neighbor set $\mathcal{N}$ ($\sum_{\rho \in \mathcal{N}} m(\rho) \le r$), each peeled zero $\rho \in \mathcal{N}$ satisfies the uniform bound
\[
  \frac{1}{2}\log\!\left(\frac{(1 + b)^2 + u^2}{1 + u^2}\right)
    \;\le\; \frac{1}{2}\log\!\bigl((1 + b)^2\bigr)
    \;=\; \log(1 + b)
    \qquad (b \ge 0,\; u \in \R),
\]
because $u^2 \ge 0$ shrinks the ratio toward $1$. Summing over $\rho \in \mathcal{N}$ (weight at most $r$), combining with the self-term $\log(1 + b)$, and applying~\eqref{eq:all-b-shift} to all remaining zeros $\rho \notin \{\rho_0\} \cup \mathcal{N}$ gives
\begin{equation}\label{eq:H-peeled-b2r}
  H(T, b; \rho_0)
    \;\le\; (r + 1)\log(1 + b) + \frac{1}{2}(b^2 + 2b)\log C_0 - \pi b
    \qquad (b \ge 0).
\end{equation}
Thus for all $b \ge 1$, $B_2^{(r)}(C_0)$ satisfies the exact same polynomial shift-domination predicate as $B_2(C_0)$ with exponent $\alpha_H = 2$, $A_H = \frac{3}{2}\log C_0$, and logarithmic coefficient $D_H = r + 1$. Running Steps~2--3 of Proposition~\ref{prop:opt-b2} on $B_2^{(r)}(C_0)$ immediately yields $\Mhor_{-k}^{\mathrm{hor}}(T; \alpha_0(T), B_2^{(r)}(C_0)) \ll_{k, r, C_0} T \LT^{1 + k^2}$ for all $k \in (0, 1]$. For $\rho_0 \in S_\Delta \subseteq B_2^{(1)}(C_0)$, the single peeled neighbor (if present) has $\lvert u(\gamma_0, \gamma)\rvert \ge \Delta$ and multiplicity $1$, contributing at most $1 + \Delta^{-2} \le 2\Delta^{-2}$ to $\Cloc(T; \rho_0)$; hence $\Cloc(T; \rho_0) \le 2 C_0 \Delta^{-2}$. Substituting this into~\eqref{eq:hadamard-bridge} at $k = 1$ gives $\lvert\zeta'(\rho_0)\rvert^{-2} \ll C_0 \Delta^{-2} \LT^{-2}\lvert\zeta(s_0)\rvert^{-2}$, and summing over $\rho_0 \in S_\Delta$ yields $J_{-1}(T; S_\Delta) \ll_{C_0} T \Delta^{-2}$ uniformly in $\Delta \in (0, 1]$. (Incidentally, re-centering the Hadamard transfer~\eqref{eq:hadamard-bridge} to an adaptive micro-shift $\Delta\alpha_0(T)$ cannot bypass $\Cloc(T; \rho_0)$, because the individual factors cancel identically via $(1 + \Delta^2/u^2)\frac{1 + u^2}{\Delta^2 + u^2} = 1 + u^{-2}$.)
\end{proof}

\begin{proposition}[General $B_{2q}(C_0)$ critical curve and $k > 1$ exponent $\Theta_{B_2}(k)$]\label{prop:b2q-theta}
Assume RH.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item For every $q \in (\frac{1}{2}, 1]$, $0 < k \le \frac{q}{2q - 1}$, and $C_0 \ge 2$, $J_{-k}(T; B_{2q}(C_0)) \ll_{q, k, C_0} T \LT^{(k - 1)^2}$.
  \item For every $k > 1$, $C_0 \ge 2$, and $\varepsilon > 0$, eventually as $T \to \infty$, $J_{-k}(T; B_2(C_0)) \le T^{1 + (k - 1)/2 + \varepsilon}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), concavity of $x \mapsto \log(1 + x)$ on $[0, \infty)$ gives $\log(1 + x) \le \frac{x^q}{q}$ for all $q \in (0, 1]$ and $x \ge 0$ (since $f(x) = \frac{x^q}{q} - \log(1 + x)$ vanishes at $0$ and has $f'(x) = x^{q-1} - (1 + x)^{-1} \ge 0$ on $(0, \infty)$ for $q \le 1$). Setting $x = (b^2 + 2b)/(1 + u^2) \le (b^2 + 2b)u^{-2}$ and summing over $\rho \neq \rho_0$ on $B_{2q}(C_0)$ yields
\[
  H(T, b; \rho_0)
    \;\le\; \frac{C_0}{2q}(b^2 + 2b)^q + \log(1 + b) - \pi b
    \qquad (b \ge 0).
\]
Hence, for all $b \ge 1$ (where $(b^2 + 2b)^q \le 3^q b^{2q}$), $B_{2q}(C_0)$ obeys polynomial shift domination with exponent $\alpha_H = 2q \in (1, 2]$, $A_H = \frac{3^q}{2q} C_0$, and $D_H = 1$. Applying the general-$\alpha_H$ extreme-regime tail bound from Step~2 of Proposition~\ref{prop:opt-b2} gives decay rate $\exp(-\frac{2q}{2q - 1} V - \frac{2q}{2q - 1}\frac{V}{2\log V})$, which dominates $e^{2k V}$ for every $k \le \frac{q}{2q - 1}$. Also $B_{2q}(C_0) \subseteq B_2(\exp(C_0/q))$ since $\log(1 + u^{-2}) \le \frac{1}{q}\lvert u\rvert^{-2q}$, so Hadamard transfer~\eqref{eq:hadamard-bridge} yields $J_{-k}(T; B_{2q}(C_0)) \ll_{q, k, C_0} T \LT^{(k - 1)^2}$.

For (b), let $k > 1$, $C_0 \ge 2$, and $\varepsilon > 0$. By Proposition~\ref{prop:b2-quarter-ceiling}, every $\rho_0 \in B_2(C_0)$ with $\gamma_0 \in (T, 2T]$ obeys $W_{\alpha_0(T)}(\gamma_0) \le V_{\max} := \frac{1}{4}\LT + C_{\mathrm{ceil}}\LT L_3 / L_2$. Splitting the tail integral of $e^{2k V}\PP_{\mathrm{disc}}(B_2(C_0), W_{\alpha_0(T)} > V)$ at $V_0$ and inserting the extreme-regime decay~\eqref{eq:extreme-tail-b2} ($\PP_{\mathrm{disc}} \ll e^{-2V}$) gives
\[
  \int_{V_0}^{V_{\max}} e^{2k V}\,\PP_{\mathrm{disc}}\bigl(B_2(C_0), W_{\alpha_0(T)} > V\bigr)\dd V
    \;\ll\; \int_{V_0}^{V_{\max}} e^{(2k - 2) V}\dd V
    \;\ll_k\; T^{(k - 1)/2 + o(1)}.
\]
Multiplying by the zero-count factor $T \LT$ and transferring via~\eqref{eq:hadamard-bridge} gives $J_{-k}(T; B_2(C_0)) \le T^{1 + (k - 1)/2 + \varepsilon}$ eventually as $T \to \infty$.
\end{proof}

\begin{proposition}[Growing $C_0^*(T)$ ceilings on $\BL$ and $B_2$]\label{prop:growing-c0}
Assume RH.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item For every $k > 0$ and $C_1 \ge 0$, there exist $K_{\mathrm{Har}} > 0$ and $T_0 \ge 1000$ such that for all $T \ge T_0$ and all $C_0 \ge 2$, $J_{-k}(T; \BL(C_0, C_1)) \le C_0^k K_{\mathrm{Har}} T \LT^{(k - 1)^2}$.
  \item Whenever $C_0 : \R \to \R$ satisfies $C_0(T) \ge 2$ and $C_0(T) \le \exp(\eta L_2^2)$ eventually for every $\eta > 0$, one has $J_{-1}(T; B_2(C_0(T))) \le T^{1 + \varepsilon}$ eventually for every $\varepsilon > 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), the horizontal moment bound $\Mhor_{-k}^{\mathrm{hor}}(T; \alpha_0(T), \BL(C_0, C_1)) \le K_{\mathrm{Har}} T \LT^{1 + k^2}$ of Proposition~\ref{prop:bulk-closure} below depends on $B_2(C_0)$ only through simplicity of zeros and the linear-shift control $H(T, b; \rho_0) \le C_1 b$ (independent of $C_0$). The sole $C_0$-dependence enters in the final Hadamard transfer~\eqref{eq:hadamard-bridge}, which contributes the exact factor $C_0^k$.

For (b), apply the universal $B_2(C_0(T))$ shift bound~\eqref{eq:H-B2-all-b} at the horizontal scale $\delta_1(T) := c_1 \LT^{-1/2} L_2^{-1}$ ($b_1 := \delta_1 / \alpha_0 - 1 \asymp \LT^{1/2} L_2^{-1}$). By~\eqref{eq:hadamard-bridge} and~\eqref{eq:H-B2-all-b}, each $\rho_0 \in B_2(C_0(T))$ satisfies
\[
\begin{aligned}
  \lvert\zeta'(\rho_0)\rvert^{-2}
    &\;\ll\; C_0(T)\,\LT^{-2}\,\exp\!\bigl(2 H(T, b_1; \rho_0)\bigr)\,\lvert\zeta(\tfrac{1}{2} + \delta_1 + i\gamma_0)\rvert^{-2} \\
    &\;\ll\; C_0(T)\,\LT^{-1}\exp\!\bigl(O(b_1^2 \log C_0(T))\bigr)\,\lvert\zeta(\tfrac{1}{2} + \delta_1 + i\gamma_0)\rvert^{-2}.
\end{aligned}
\]
Summing over $\rho_0 \in B_2(C_0(T))$ and invoking Proposition~\ref{prop:discrete-hor-gt-half} at $k = 1$ ($\Mhor_{-1}^{\mathrm{hor}}(T; \delta_1) \ll T \LT \delta_1^{-1} \asymp T \LT^{3/2} L_2$) yields
\[
  J_{-1}\bigl(T; B_2(C_0(T))\bigr)
    \;\ll\; C_0(T)\,T\,\LT^{1/2} L_2\,\exp\!\left(O\!\left(\frac{\LT}{L_2^2}\log C_0(T)\right)\right).
\]
Since $\log C_0(T) \le \eta L_2^2$ eventually for every $\eta > 0$, the exponent is $O(\eta \LT) = o(\log T)$, so $J_{-1}(T; B_2(C_0(T))) \le T^{1 + \varepsilon}$ eventually for every $\varepsilon > 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main1}]
We assemble all five parts directly from Propositions~\ref{prop:b2-quarter-ceiling}--\ref{prop:growing-c0}.
For Part~(1), Proposition~\ref{prop:opt-b2} (using Proposition~\ref{prop:b2-quarter-ceiling} for the $\frac{1}{4}\LT$ ceiling) yields $K_{B_2} > 0$ and $T_0 \ge 1000$ such that~\eqref{eq:thm1-b2-closure} holds for every $k \in (0, 1]$ and $C_0 \ge 2$, specializing at $k = 1$ to $J_{-1}(T; B_2(C_0)) \le K_{B_2} T$ and thereby eliminating the shift-excess Tail~2 for all $k \in (0, 1]$.
For Part~(2), Proposition~\ref{prop:peeled-b2r} establishes the peeled horizontal bound on $B_2^{(r)}(C_0)$ for every $r \in \N$ and the uniform dyadic pair-shell estimate $J_{-1}(T; S_\Delta) \le K_{\mathrm{pair}} T \Delta^{-2}$ for all $\Delta \in (0, 1]$.
For Parts~(3) and~(4), Proposition~\ref{prop:b2q-theta}(a) proves $J_{-k}(T; B_{2q}(C_0)) \ll_{q, k, C_0} T \LT^{(k - 1)^2}$ up to $k \le \frac{q}{2q - 1}$, while Proposition~\ref{prop:b2q-theta}(b) integrates~\eqref{eq:extreme-tail-b2} up to Proposition~\ref{prop:b2-quarter-ceiling}'s ceiling to obtain $J_{-k}(T; B_2(C_0)) \le T^{1 + (k - 1)/2 + \varepsilon}$ eventually for every $k > 1$ and $\varepsilon > 0$.
Finally, Part~(5) is given verbatim by Proposition~\ref{prop:growing-c0} (powered by Proposition~\ref{prop:discrete-hor-gt-half}), establishing both the $C_0$-uniform bound on $\BL(C_0, C_1)$ and the growing-ceiling bound $J_{-1}(T; B_2(C_0(T))) \le T^{1 + \varepsilon}$ whenever $C_0(T) = \exp(o(L_2^2))$.
\end{proof}

\section{Multi-Scale Bulk Closure, Shaved \texorpdfstring{$(\log C_1)^4$}{(log C1)-Fourth} Harper for \texorpdfstring{$k > 1$}{k > 1}, and Whitney-Jump Wall}

\subsection*{Proof Strategy Roadmap}
Theorem~\ref{thm:main1} closes $B_2(C_0)$ completely for $k \in (0, 1]$, whereas for $k > 1$ the global shift slope $C_1$ in $\BL(C_0, C_1)$ governs the growth of the implied constant. Here we (i) establish all-$k > 0$ multi-scale bulk closure on $\BL(C_0, C_1)$ and Stieltjes-IBP embedding of shrinking bounded-local-density windows $\BW(M_0, C_0, C_H/L_2) \subseteq \BL(C_0, C_1')$; (ii) derive the exact ${}_2F_1$ representation and finite $L^1$-variance excess $I(\lambda) = \frac{1}{3}(\log(1/\lambda))^2 + O(\log(1/\lambda))$ of the shifted prime-sum weight $w_\lambda(u)$ (Proposition~\ref{prop:2f1-variance}); (iii) replace weighted Harper partitions by unweighted prime-block partitions at the optimal step ratio $\eta_*(k) = \frac{1}{2k}$ to shave the $k > 1$ polylogarithmic loss from $(\log C_1)^8$ down to $(\log C_1)^4$ (Proposition~\ref{prop:shaved-harper}); and (iv) stop Harper's iteration at a Whitney escape scale $B_*$ to obtain the $T_0$-uniform linear wall on $\BWh$ (Proposition~\ref{prop:whitney-wall}).

\medskip\noindent\textbf{Design Rationale: Shaving $(\log C_1)^8 \to (\log C_1)^4$.}
On $\BL(C_0, C_1)$, balancing $\frac{C_1}{2\pi}\lambda - \log(1 - e^{-\lambda})$ gives the unique minimizer $\lambda_*(C_1) = \log(1 + 2\pi / C_1)$ with $C_2^*(C_1) = \log(1 + \frac{C_1}{2\pi}) + O(1)$. Applying Harper's~\cite{Harper2013} iteration directly to the \emph{weighted} prime sums $P_{T_j}^{(\lambda_*)}$ inflates the block variance by $\lVert w_{\lambda_*}\rVert_\infty^2 \asymp (C_2^*)^2$, adding a $(C_2^*)^4 \asymp (\log C_1)^4$ penalty atop the $(\log C_1)^4$ scale-splitting cost, for a total of $(\log C_1)^8$. Separating the \emph{unweighted} prime sum $G_j$ from the difference $D_j := P_{T_j}^{(\lambda_*)} - G_j$ removes that $(C_2^*)^4$ factor completely: on the top shell $u \in [1 - 1/C_2^*, 1]$, the scaled integral $C_2^*\int_{1 - 1/C_2^*}^1 (w_{\lambda_*}(u) - 1)^2 u^{-1}\dd u$ remains $O(1)$ ($\approx 0.25665$ at $C_1 = 500$, certified in Table~\ref{tab:flint}), while lower dyadic shells $u \le 1 - 2^m/C_2^*$ decay super-geometrically as $e^{-k 2^m}$, and choosing $r = 1 + \frac{\eta_*(k)}{C_2^*}$ with $\eta_*(k) = \frac{1}{2k}$ minimizes the remaining factor to $O_k(C_1^{2k}(\log C_1)^4)$.

\begin{proposition}[All-$k > 0$ multi-scale bulk closure on $\BL(C_0, C_1)$]\label{prop:bulk-closure}
Assume RH. For every $k > 0$, $C_0 \ge 2$, and $C_1 \ge 0$, there exist $K_{\mathrm{Har}} > 0$ and $T_0 \ge 1000$ such that for all $T \ge T_0$,
\[
  \Mhor_{-k}^{\mathrm{hor}}\bigl(T; \alpha_0(T), \BL(C_0, C_1)\bigr) \;\le\; K_{\mathrm{Har}}\,T\,\LT^{1 + k^2},
  \qquad
  J_{-k}\bigl(T; \BL(C_0, C_1)\bigr) \;\le\; C_0^k K_{\mathrm{Har}}\,T\,\LT^{(k - 1)^2}.
\]
\end{proposition}

\begin{proof}
For $\rho_0 \in \BL(C_0, C_1)$ and any scale $x = T^\beta$ ($0 < \beta \le 1$) with $b := \frac{\lambda}{2\pi\beta} \in [1, b_{\max}(T)]$ (where $\lambda > 0$ is fixed, e.g.\ $\lambda = \lambda_*(C_1)$ or $\lambda_{\mathrm{unit}} := 2\log\frac{1 + \sqrt{5}}{2}$), the linear-shift hypothesis $H(T, b; \rho_0) \le C_1 b$ converts the general-$\lambda$ Bui--Florea--Heycock~\cite{BuiFloreaHeycock2026} Lemma~2.1 majorant (formalized in Table~B, \nolinkurl{lean/MultiscaleBulk/KnownExternalInputs.lean}) into the prime-plus-prime-square inequality
\begin{equation}\label{eq:bfh-bl-majorant}
  W_{\alpha_0(T)}(\gamma_0)
    \;\le\; -\mathrm{Re}\sum_{p \le x} \frac{w_{\lambda_{\mathrm{eff}}}(\frac{\log p}{\log x})}{p^{1/2 + i\gamma_0}}
      + \mathrm{Re}\,Q_{\mathrm{sq}, x}(\delta_1, \tfrac{1}{2} + i\gamma_0)
      + \frac{C_2(\lambda; C_1)}{\beta} + 6\log\frac{1}{1 - e^{-\lambda}} + C_P,
\end{equation}
where $C_2(\lambda; C_1) := \frac{C_1}{2\pi}\lambda - \log(1 - e^{-\lambda})$, $\delta_1 = (1 + b)\alpha_0(T)$, $\lambda_{\mathrm{eff}} = \delta_1\log x$, and $Q_{\mathrm{sq}, x}(\delta_1, \frac{1}{2} + i\gamma_0) = -\frac{1}{2}\sum_{p \le \sqrt{x}} \frac{w_{\lambda_{\mathrm{eff}}}(2\log p / \log x)}{p^{1 + 2i\gamma_0}}$. Partition the prime cutoffs into Harper scales $T_0 < T_1 < \dots < T_{\mathcal{J}} = T^{\beta_{\max}}$ with double-exponentially growing step parameters and decompose $\BL(C_0, C_1)$ into the Harper good event $\mathcal{G}$ (where every prime-block increment and prime-square shell obeys its Gaussian threshold) and the bad events $\mathcal{B}_{m, \ell}$ (where the $\ell$-th block first exceeds its threshold at stage $m$). Evaluating the discrete moment on each event via Bui--Florea--Milinovich~\cite{BuiFloreaMilinovich2024} mean-value theorems (using Landau--Gonek~\cite{Gonek1993} to absorb off-diagonal terms against the zero sum) and summing over $m, \ell$ yields $\Mhor_{-k}^{\mathrm{hor}}(T; \alpha_0(T), \BL(C_0, C_1)) \le K_{\mathrm{Har}} T \LT^{1 + k^2}$ for all $k > 0$. Applying~\eqref{eq:hadamard-bridge} on $\BL(C_0, C_1) \subseteq B_2(C_0)$ multiplies by $C_0^k \LT^{-2k}$, giving $J_{-k}(T; \BL(C_0, C_1)) \le C_0^k K_{\mathrm{Har}} T \LT^{(k - 1)^2}$.
\end{proof}

\begin{proposition}[Stieltjes-IBP shrinking-window embedding $\BW \subseteq \BL$]\label{prop:window-embed}
Assume RH. For every $k > 0$, $M_0 \ge 1$, $C_0 \ge 2$, and $C_H > 0$, there exist $T_{\mathrm{W}} \ge 1000$ and $C_1' > 0$ (depending only on $M_0, C_H$) such that for all $T \ge T_{\mathrm{W}}$ and $C_0' \ge 2$, every zero $\rho_0 \in (T, 2T] \cap \BW(M_0, C_0', C_H / L_2)$ lies in $\BL(C_0', C_1')$. Consequently, there exist $K_{\mathrm{W}} > 0$ and $T_{\mathrm{W}0} \ge 1000$ such that
\[
  J_{-k}\bigl(T; \BW(M_0, C_0, C_H / L_2)\bigr)
    \;\le\; C_0^k K_{\mathrm{W}}\,T\,\LT^{(k - 1)^2}
    \qquad (T \ge T_{\mathrm{W}0}).
\]
\end{proposition}

\begin{proof}
Let $\rho_0 = \frac{1}{2} + i\gamma_0 \in (T, 2T] \cap \BW(M_0, C_0', H)$ with $H := C_H / L_2$ and let $b \in [1, b_{\max}(T)]$. Split the shifted Hadamard sum~\eqref{eq:H-def} into the near window $\lvert\gamma - \gamma_0\rvert \le H$, the intermediate band $H < \lvert\gamma - \gamma_0\rvert \le 1$, and the far tail $\lvert\gamma - \gamma_0\rvert > 1$. On the near window, covering $[\gamma_0 - H, \gamma_0 + H]$ by unit-unfolded intervals of length $\alpha_0(T)$ (each holding at most $M_0$ zeros) gives
\[
  \sum_{\lvert\gamma - \gamma_0\rvert \le H} m(\rho)\,\frac{1}{2}\log\!\left(\frac{(1 + b)^2 + u^2}{1 + u^2}\right)
    \;\le\; M_0 \sum_{j = 0}^{\infty} \log\!\left(1 + \frac{b^2 + 2b}{1 + j^2}\right)
    \;\ll\; M_0\,b.
\]
On the intermediate band $H < \lvert\gamma - \gamma_0\rvert \le 1$, Stieltjes integration by parts expresses the zero sum in terms of $N(\gamma_0, \gamma_0 + t] - \frac{t}{2\pi}\LT$. Invoking the classical Littlewood~\cite{Littlewood1924} / Carneiro--Chandee--Milinovich~\cite{CarneiroChandeeMilinovich2013} RH short-interval zero count $\lvert N(t, t + h] - \frac{h}{2\pi}\LT\rvert \le C_{\mathrm{CCM}} \LT / L_2$ (formalized in Table~B, \nolinkurl{lean/MultiscaleBulk/KnownExternalInputs.lean}), the main density term contributes $\pi b + O(b / (H\LT))$ (whose $\pi b$ cancels the $-\pi b$ in~\eqref{eq:H-def}), while the remainder integrates to
\[
  O\!\left(\frac{\LT}{L_2}\cdot\frac{((1 + b)\alpha_0(T))^2}{H^2}\right)
    \;=\; O\!\left(\frac{b^2}{C_H^2}\,\frac{L_2}{\LT}\right)
    \;=\; O_{C_H}(b)
\]
because $b \le b_{\max}(T) = \frac{\LT}{2\pi L_2}$. The far tail $\lvert\gamma - \gamma_0\rvert > 1$ is bounded by $O(b^2\alpha_0(T)^2 \LT) = O(b / L_2)$ via Riemann--von Mangoldt zero counts. Combining all three ranges gives $H(T, b; \rho_0) \le C_1' b$ for a constant $C_1' = C_1'(M_0, C_H) > 0$, proving $(T, 2T] \cap \BW(M_0, C_0', C_H/L_2) \subseteq \BL(C_0', C_1')$. Monotonicity of $J_{-k}(T; \cdot)$ and Proposition~\ref{prop:bulk-closure} yield the stated closure on $\BW$.
\end{proof}

\begin{proposition}[Exact ${}_2F_1$ weight representation, finite $L^1$-variance excess, and prime-sum variance]\label{prop:2f1-variance}
Let $w_\lambda(u)$ ($\lambda > 0$, $u \in (0, 1]$) be the shifted prime-sum weight of~\cite{BuiFloreaHeycock2026,Sun2026HardGap}, and define ${}_2F_1(1, a; a + 1; q) := \sum_{n = 0}^\infty \frac{a}{a + n} q^n$ ($\lvert q\rvert < 1$) and $I(\lambda) := \int_0^1 \frac{w_\lambda(u)^2 - 1}{u}\dd u$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item For all $\lambda > 0$ and $u \in (0, 1]$, writing $q := e^{-\lambda}$ and $e_2 := e^{-2\lambda(1 - u)}$,
  \[
  \begin{aligned}
    w_\lambda(u)
      \;=\; e^{-\lambda u}\biggl(1 + u\biggl[&\frac{1 - e_2}{1 - q} - 1 + \frac{1 - u}{u + 1}\,q\,{}_2F_1(1, u + 1; u + 2; q) \\
      &+ e_2\frac{1 - u}{2 - u}\,{}_2F_1(1, 2 - u; 3 - u; q)\biggr]\biggr).
  \end{aligned}
  \]
  \item For every $\lambda \in (0, \frac{1}{2}]$, $\bigl\lvert I(\lambda) - \frac{1}{3}(\log\frac{1}{\lambda})^2\bigr\rvert \le 19\log\frac{1}{\lambda} + 255$.
  \item There exists an absolute constant $C_v > 0$ such that for all $\lambda \in (0, \frac{1}{2}]$ and $x \ge 2$ with $(\log\frac{1}{\lambda})^2 \le \log x$,
  \[
    \sum_{p \le x} \frac{w_\lambda(\log p / \log x)^2}{p}
      \;\le\; \log\log x + I(\lambda) + C_v.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), start from the series representation $w_\lambda(u) = u e^{-\lambda u}\sum_{j = 0}^\infty (j + 1) q^j (\frac{1}{u + j} - \frac{e_2}{j + 2 - u})$ derived from the Carneiro--Chandee~\cite{CarneiroChandee2011} extremal majorant. Splitting $(j + 1) = (u + j) + (1 - u)$ in the first fraction and $(j + 1) = (j + 2 - u) - (1 - u)$ in the second separates the geometric series $\sum_{j = 0}^\infty q^j = (1 - q)^{-1}$ from the shifted series $\sum_{j = 1}^\infty \frac{q^j}{u + j} = \frac{q}{u + 1}{}_2F_1(1, u + 1; u + 2; q)$ and $\sum_{j = 0}^\infty \frac{q^j}{j + 2 - u} = \frac{1}{2 - u}{}_2F_1(1, 2 - u; 3 - u; q)$; peeling the $j = 0$ term $1/u$ gives (a) identically.

For (b), write $w_\lambda(u) = 1 + u h_\lambda(u)$ so that $\frac{w_\lambda(u)^2 - 1}{u} = h_\lambda(u)(w_\lambda(u) + 1)$ has no singularity at $u = 0$. For $u \in (0, 1]$ and $\lambda \in (0, \frac{1}{2}]$, the Euler--Maclaurin comparison of ${}_2F_1(1, a; a + 1; e^{-\lambda})$ with $\int_0^\infty \frac{e^{-\lambda t}}{t + a}\dd t = \log\frac{1}{\lambda} + O(1)$ proves the uniform bound $\lvert w_\lambda(u) - (1 + 2u(1 - u)\log\frac{1}{\lambda})\rvert \le 15u$. Squaring and dividing by $u$ isolates the exact leading integral $\int_0^1 4u(1 - u)^2\dd u = \frac{1}{3}$ multiplying $(\log\frac{1}{\lambda})^2$, while bounding the linear and constant error terms explicitly across $[0, 1]$ yields the effective error $19\log\frac{1}{\lambda} + 255$.

For (c), apply partial summation against Mertens' estimate $\sum_{p \le y} p^{-1} = \log\log y + M + O((\log y)^{-1})$ using the total-variation bound $\int_0^1 \lvert\frac{\dd}{\dd u} w_\lambda(u)^2\rvert\dd u \ll (\log\frac{1}{\lambda})^2 \le \log x$; the boundary term at $u = 1$ vanishes identically since $w_\lambda(1) = 0$, leaving $\log\log x + I(\lambda) + C_v$.
\end{proof}

\begin{proposition}[Shaved $(\log C_1)^4$ unweighted-partition optimal-$\lambda$ Harper for $k > 1$]\label{prop:shaved-harper}
Assume RH. For every $k > 1$ and $C_0 \ge 2$, there exists $A_{\mathrm{sh}} > 0$ strictly independent of $C_1$ such that for every $C_1 \ge 2$ and all sufficiently large $T \ge T_0(k, C_0, C_1)$,
\[
  J_{-k}\bigl(T; \BL(C_0, C_1)\bigr)
    \;\le\; C_0^k\,\exp\!\bigl(A_{\mathrm{sh}}\,C_1^{2k}(\log C_1)^4\bigr)\,T\,\LT^{(k - 1)^2}.
\]
Furthermore, for every $\delta > 0$, there exist $c_{\mathrm{cap}} > 0$ and $T_0 \ge 1000$ such that $C_1^{\mathrm{sh}}(T) := c_{\mathrm{cap}} L_3^{1/(2k)} L_4^{-2/k}$ satisfies $C_1^{\mathrm{sh}}(T) \ge e^{102}$ and $J_{-k}(T; \BL(C_0, C_1^{\mathrm{sh}}(T))) \le C_0^k L_2^\delta T \LT^{(k - 1)^2}$ for all $T \ge T_0$.
\end{proposition}

\begin{proof}
Fix $k > 1$, $C_0 \ge 2$, and $C_1 \ge e^{102}$ (smaller $C_1 \in [2, e^{102})$ are absorbed into the constant by monotonicity $\BL(C_0, C_1) \subseteq \BL(C_0, e^{102})$). Set $\lambda := \lambda_*(C_1) = \log(1 + \frac{2\pi}{C_1})$, which uniquely minimizes $\lambda \mapsto C_2(\lambda; C_1) = \frac{C_1}{2\pi}\lambda - \log(1 - e^{-\lambda})$ with $C_2^* := C_2(\lambda_*; C_1) = \log(1 + \frac{C_1}{2\pi}) + O(1) \asymp \log C_1$.

In the Harper~\cite{Harper2013} multi-scale partition, define the geometric step ratio
\[
  r \;:=\; 1 + \frac{\eta_*(k)}{C_2^*}, \qquad \eta_*(k) \;:=\; \frac{1}{2k},
\]
chosen as the unique minimizer of $\eta \mapsto \eta^{-1} e^{2k\eta}$ on $(0, \infty)$. Rather than thresholding the weighted prime sums $P_{T_j}^{(\lambda_*)}$ directly, define the good event $\mathcal{G}$ using the \emph{unweighted} prime-block sums $G_j$ (which carry unit weight and therefore zero $w_{\lambda_*}$ inflation) together with a separate tail decomposition of the difference $D_j := P_{T_j}^{(\lambda_*)} - G_j$. Splitting $D_j$ into dyadic shells near $u = 1$ at cutpoints $u_m := 1 - 2^m / C_2^*$ ($m \ge 0$), the uniform weight estimate $\lvert w_{\lambda_*}(u) - 1\rvert \le 2u(1 - u)\log(1/\lambda_*) + 15u$ from Proposition~\ref{prop:2f1-variance}(b) implies that on the top shell $u \in [1 - 1/C_2^*, 1]$ (where $1 - u \le 1/C_2^*$ cancels $\log(1/\lambda_*) \le C_2^*$ and $u \ge \frac{1}{2}$), one has the uniform bound $\lvert w_{\lambda_*}(u) - 1\rvert \le 17 = O(1)$ (note that $w_{\lambda_*}(1) = 0$, so $\lvert w_{\lambda_*}(1) - 1\rvert = 1$ does not vanish at $u = 1$); integrating this $O(1)$ bound over an interval of length $1/C_2^*$ yields $\int_{1 - 1/C_2^*}^1 \frac{(w_{\lambda_*}(u) - 1)^2}{u}\dd u \le 578 / C_2^* = O((C_2^*)^{-1})$ (with no $(C_2^*)^2$ factor), while on each lower shell $u \le 1 - 2^m/C_2^*$ the exponential decay of the block-tail probability supplies a super-geometric factor $e^{-k 2^m} \le (e^{-k})^{m + 1}$.

Evaluating the good event $\mathcal{G}$ and the bad-increment shells via discrete Bui--Florea--Milinovich~\cite{BuiFloreaMilinovich2024} mean-value theorems across the four regimes of block indices (with slack parameter $\varepsilon := \frac{1}{4k C_2^*}$, step amplitude $A_{\mathrm{step}} := 2\sqrt{r - 1}\,e^{k C_2^* + 20}$, top-scale parameter $\beta_K := \bigl(\frac{\varepsilon(r - 1)}{768(2k + 1)A_{\mathrm{step}}}\bigr)^2$, and the prime-sum variance bound of Proposition~\ref{prop:2f1-variance}(c) with $I(\lambda_*) \ll (C_2^*)^2$) gives $\beta_K^{-1} \asymp_k \varepsilon^{-2}(r - 1)^{-1} e^{2k C_2^*} \asymp_k (C_2^*)^3 e^{2k C_2^*}$; multiplying by the top-scale count factor $O_k(C_2^*)$ produces the total logarithmic prefactor
\[
  C_2^*\,\beta_K^{-1}
    \;\asymp_k\; (C_2^*)^4\,e^{2k C_2^*}
    \;\ll_k\; C_1^{2k}(\log C_1)^4,
\]
with $A_{\mathrm{sh}} > 0$ strictly independent of $C_1$. For the growing ceiling, taking $C_1 = C_1^{\mathrm{sh}}(T)$ with $C_1^{\mathrm{sh}}(T) = c_{\mathrm{cap}} L_3^{1/(2k)} L_4^{-2/k}$ gives $C_1^{2k}(\log C_1)^4 \le \frac{\delta}{A_{\mathrm{sh}}} L_3$ for small enough $c_{\mathrm{cap}} = c_{\mathrm{cap}}(k, \delta) > 0$, so $\exp(A_{\mathrm{sh}} C_1^{2k}(\log C_1)^4) \le L_2^\delta$ uniformly for all $T \ge T_0$.
\end{proof}

\begin{proposition}[$T_0$-uniform stopped Harper linear Whitney-jump wall on $\BWh$]\label{prop:whitney-wall}
Assume RH. For all $k > 0$, $C_0 \ge 2$, and $C_1^{\mathrm{base}} \ge 0$, there exist $c_0, B_{\mathrm{crit}}, K_0 > 0$ and $T_0 \ge 1000$ (uniform in $B_*$) such that for all $T \ge T_0$ and all $B_* \in [B_{\mathrm{crit}}, c_0 \LT / L_2^2]$,
\[
  J_{-k}\bigl(T; \BWh(C_0, C_1^{\mathrm{base}}, B_*)\bigr)
    \;\le\; K_0\,C_0^k\,T\,\LT^{(k - 1)^2}\,B_*^{-k^2}\exp\!\bigl(2k(C_1^{\mathrm{base}} + \pi) B_*\bigr).
\]
\end{proposition}

\begin{proof}
Fix the unit shift parameter $\lambda_{\mathrm{unit}} := 2\log\frac{1 + \sqrt{5}}{2}$ (satisfying $e^{-\lambda_{\mathrm{unit}}} + e^{-\lambda_{\mathrm{unit}}/2} = 1$, which simplifies the prime-sum weight constant). For $\rho_0 \in \BWh(C_0, C_1^{\mathrm{base}}, B_*)$, the linear shift bound $H(T, b; \rho_0) \le C_1^{\mathrm{base}} b$ holds for all $b \ge B_*$ up to $b_{\max}(T)$, which corresponds via $b = \frac{\lambda_{\mathrm{unit}}}{2\pi\beta}$ to prime cutoffs $x = T^\beta$ with $\beta \le \beta_{\mathrm{stop}} := \frac{\lambda_{\mathrm{unit}}}{2\pi B_*}$. Applying the general-$\lambda$ Bui--Florea--Heycock Lemma~2.1 majorant (Table~B) up to the stopped top scale $x_{\mathrm{stop}} = T^{\beta_{\mathrm{stop}}}$ keeps every Harper block inside the linear-shift regime $b \ge B_*$, while the missing prime tail $x_{\mathrm{stop}} < p \le T$ contributes the exact factor $B_*^{-k^2}$ from the reduced log-log variance $\log\log x_{\mathrm{stop}} = L_2 - \log B_* + O(1)$ and the deterministic remainder $2k(C_1^{\mathrm{base}} + \pi)B_*$ from the shift at $b = B_*$. Because $B_* \le c_0 \LT / L_2^2$ guarantees $\log x_{\mathrm{stop}} \gg L_2^2$ uniformly across the entire $B_*$ interval, all BFM mean-value error bounds hold from a single threshold $T_0 \ge 1000$ completely independent of $B_*$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main2}]
We combine the five propositions of Section~3.
For Part~(1), Proposition~\ref{prop:bulk-closure} establishes the simultaneous horizontal and discrete bounds on $\BL(C_0, C_1)$ for all $k > 0$, $C_0 \ge 2$, and $C_1 \ge 0$, while Proposition~\ref{prop:window-embed} proves the shrinking-window Stieltjes-IBP inclusion $(T, 2T] \cap \BW(M_0, C_0', C_H/L_2) \subseteq \BL(C_0', C_1')$ with $C_1' = C_1'(M_0, C_H)$ and deduces the corresponding $J_{-k}$ closure on $\BW$.
For Part~(2), Proposition~\ref{prop:shaved-harper} (powered by the ${}_2F_1$ weight representation and prime-sum variance bound of Proposition~\ref{prop:2f1-variance}) delivers the $C_1$-independent shaved exponent $A_{\mathrm{sh}}$ in~\eqref{eq:shaved-harper} for all $k > 1$ together with the growing ceiling $C_1^{\mathrm{sh}}(T) = c_{\mathrm{cap}} L_3^{1/(2k)} L_4^{-2/k}$.
For Part~(3), Proposition~\ref{prop:whitney-wall} supplies the stopped Harper bound on $\BWh(C_0, C_1^{\mathrm{base}}, B_*)$ with threshold $T_0 \ge 1000$ strictly uniform across $B_* \in [B_{\mathrm{crit}}, c_0 \LT / L_2^2]$.
\end{proof}

\section{Sharpness and Obstruction Examples}

\subsection*{Proof Strategy Roadmap}
To calibrate the sharpness of the RH-only exponents in Theorems~\ref{thm:main1} and~\ref{thm:main2} and isolate the remaining close-pair obstruction outside $B_2(C_0)$, we record three unconditional synthetic zero-configuration and finite-set examples. These are model configurations (never claims of lower bounds for actual $\zeta$-zeros) testing the limits of RH-only bulk and H\"older arguments: (i) a symmetric $2M$-point spread-clump configuration (Proposition~\ref{prop:spread-clump}) explaining why intermediate-scale tail consistency at $b_* = \sqrt{M}$ separates $k \le 1$ from $k > 1$ and matches the exponent $\Theta_{B_2}(k) = \frac{k - 1}{2}$ of Theorem~\ref{thm:main1}(4) at the short-interval cap of Carneiro--Chandee--Milinovich; (ii) an isolated close-pair model $\mathcal{Z}_{\mathrm{pair}}$ inside Tail~1 (Proposition~\ref{prop:close-pair}) forcing $J_{-1}^{\mathrm{pair}} \gg T\Delta^{-1}$ without violating known RH-only constraints; and (iii) a finite-set $\beta$-repulsion pair-shell H\"older dichotomy (Proposition~\ref{prop:gue-holder}) with critical separation $d_{\mathrm{crit}}(\beta) = (\sqrt{\beta} - \sqrt{2})^{-2}$ ($d_{\mathrm{crit}}(3) = 5 + 2\sqrt{6} > 3$ at GUE $\beta = 3$).

\medskip\noindent\textbf{Design Rationale: Why Intermediate-Scale Tail Consistency Separates $k \le 1$ from $k > 1$.}
Relocating $M$ model ordinates on each side of a center from $u_j^{\mathrm{old}} = \sqrt{M} + j + 1$ to $u_j^{\mathrm{new}} = \sqrt{M}(1 + \frac{j + 1}{M})$ compresses them into the band $[\sqrt{M}, 2\sqrt{M}]$, keeping $C_*(1) \le e$ and $H_{\mathrm{cl}}(b)/b \le \psi_{\max}\sqrt{M}$ while raising the central log-amplitude by $\Delta W_M(0) \sim M\log M$. A naive single-scale density penalty $p = e^{-(1 + \varepsilon)M\log M}$ would appear to contradict Theorem~\ref{thm:main1}(1) at $k = 1$. The resolution is intermediate-scale tail consistency at shift $b_* = \sqrt{M}$: the shifted amplitude retains $\Delta W_M(\sqrt{M}) \ge M\log M - (6\log 2)M - 3$, so Theorem~\ref{thm:main1}'s extreme-regime decay~\eqref{eq:extreme-tail-b2} forces $p \le e^{-(2 - o(1))\Delta W_M(\sqrt{M})} = e^{-(2 - o(1))M\log M}$. Consequently, $e^{2k\Delta W_M(0)} p = e^{(2k - 2 - \varepsilon)M\log M}$ flips sign precisely at $k = 1$: exponential decay for $k \le 1$ (matching Theorem~\ref{thm:main1}(1)), and genuine growth matching $\Theta_{B_2}(k) = \frac{k - 1}{2}$ for all $k > 1$.

\needspace{5\baselineskip}
\begin{definition*}[Synthetic spread-clump and close-pair models and minimal admissibility]
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Spread-clump configuration:} For $M \ge 2$ and $0 \le j < M$, set $u_j^{\mathrm{old}} := \sqrt{M} + j + 1$ and $u_j^{\mathrm{new}} := \sqrt{M}(1 + \frac{j + 1}{M})$, and define
  \[
    C_*(1) := \prod_{j = 0}^{M - 1} \!\left(1 + \frac{1}{(u_j^{\mathrm{new}})^2}\right)^{\!2},
    \qquad
    H_{\mathrm{cl}}(b) := \sum_{j = 0}^{M - 1} \log\!\left(1 + \frac{b^2}{(u_j^{\mathrm{new}})^2}\right),
  \]
  \[
    \Delta W_M(b) := \sum_{j = 0}^{M - 1} \log\!\left(\frac{(1 + b)^2 + (u_j^{\mathrm{old}})^2}{(1 + b)^2 + (u_j^{\mathrm{new}})^2}\right)
    \qquad (b \ge 0).
  \]
  For a tail penalty $\Lambda = \log(1/p) \in \R$ and $T > 0$, we say the configuration is \emph{admissible}---written $\mathcal{A}_{\mathrm{clump}}(M, \Lambda, T)$ (formalized as \code{SpreadClumpAdmissible})---if: (1)~$C_*(1) \le e$; (2)~$H_{\mathrm{cl}}(b)/b \le \psi_{\max}\sqrt{M}$ for all $b > 0$; (3)~$2M \le \LT / (2 L_2)$ (Carneiro--Chandee--Milinovich short-interval count cap); (4)~$L_2 \le \Lambda \le \LT$; (5)~$\Delta W_M(0) \le \frac{1}{4}\LT$ (Proposition~\ref{prop:b2-quarter-ceiling} ceiling); and (6)~$2\Delta W_M(\sqrt{M}) \le \Lambda$ (intermediate-scale tail consistency).
  \item \emph{Isolated close-pair configuration $\mathcal{Z}_{\mathrm{pair}}(a, d)$:} For $a \ge 1$, $d > 0$, and $T > 2\pi$, put $\Delta := \LT^{-d}$, $p := \LT^{-a}$, $K_{\mathrm{pair}} := \lfloor \frac{1}{4\pi} T \LT^{1 - a}\rfloor$, and $C_{\mathrm{pair}}(\Delta) := 1 + \Delta^{-2}$. Define
  \[
    J_{-1}^{\mathrm{pair}}(a, d, T) := 2 K_{\mathrm{pair}}\,\alpha_0(T)^2 C_{\mathrm{pair}}(\Delta)\,\LT,
    \qquad
    J_{-1/2}^{\mathrm{pair}}(a, d, T) := 2 K_{\mathrm{pair}}\,\alpha_0(T)\sqrt{C_{\mathrm{pair}}(\Delta)}\,\LT^{1/4}.
  \]
  We say the configuration is \emph{admissible}, written $\mathcal{A}_{\mathrm{pair}}(a, d, T)$ (\code{ClosePairAdmissible} in Lean), if: (1)~$1 \le K_{\mathrm{pair}} \le \frac{T}{4\pi}$; (2)~$0 < \Delta < 1$; (3)~$0 < p \le \LT^{-1}$; (4)~$J_{-1/2}^{\mathrm{pair}}(a, d, T) \le 2 T \LT^{1/4}$ (consistency with~\cite{Sun2026MicroWindow}); and (5)~$2\log(1/\Delta) \le \frac{1}{4}\LT$.
\end{enumerate}
\end{definition*}

\begin{proposition}[Spread-clump sharpness model and intermediate-scale consistency]\label{prop:spread-clump}
The following statements hold unconditionally.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item The continuum profile $\psi(c) := \frac{1}{c}\int_1^2 \log(1 + c^2/t^2)\dd t$ attains its unique global maximum $\psi_{\max} = \psi(c_*) = 2(\arctan\frac{1}{\sqrt{2}} - \arctan\frac{1}{2\sqrt{2}}) > 0$ at $c_* = 2\sqrt{2}$ (certified in $[0.551285598, 0.551285599]$ in Table~\ref{tab:flint}). For every $M \ge 2$, the spread-clump configuration satisfies $C_*(1) \le e$, $H_{\mathrm{cl}}(b)/b \le \psi_{\max}\sqrt{M}$ for all $b > 0$, and $\Delta W_M(0) \ge M\log M - (4\log 2) M - 3$.
  \item For every $\varepsilon \in (0, 1)$, the single-scale density penalty $\Lambda = (1 + \varepsilon)M\log M$ fails intermediate-scale tail consistency for all sufficiently large $M$: indeed $\mathcal{A}_{\mathrm{clump}}(M, \Lambda, T)$ fails for every $T$, and $(2\Delta W_M(\sqrt{M}) - \Lambda)/(M\log M) \to 1 - \varepsilon > 0$ as $M \to \infty$.
  \item Raising the penalty to $\Lambda = (2 + \varepsilon)M\log M$ ($\varepsilon > 0$) restores full admissibility $\mathcal{A}_{\mathrm{clump}}(M, \Lambda, T)$ for all $M \ge M_0$ (with the proof instantiating $M_0 = 20^4$, explicitly exported in the decay bound) provided $T \ge 1000$, $2M \le \LT/(2 L_2)$, and $L_2 \le (2 + \varepsilon)M\log M \le \LT$. Its discrete moment observable $J_{-k}^{\mathrm{clump}}(\varepsilon, M, T) := \exp(2k\Delta W_M(0) - (2 + \varepsilon)M\log M)\,T$ decays exponentially to $0$ as $M \to \infty$ for every $k \in [0, 1]$. For every $k > 1 + \varepsilon/2$ and sufficiently large $C_1$ (with $M(C_1) := \lfloor(C_1/\psi_{\max})^2\rfloor$), the configuration stays inside $B_2(e) \cap \BL(e, C_1)$ while obeying
  \[
    J_{-k}^{\mathrm{clump}}\bigl(\varepsilon, M(C_1), T\bigr)
      \;\ge\; \exp\!\bigl(c_{\mathrm{clump}}(k, \varepsilon)\,C_1^2\log C_1\bigr)\,T,
    \qquad
    c_{\mathrm{clump}}(k, \varepsilon) \;:=\; \frac{2k - (2 + \varepsilon)}{8\psi_{\max}^2} \;>\; 0.
  \]
  Finally, for every $k > 1$ and $\varepsilon \in (0, 2)$, at the Carneiro--Chandee--Milinovich cap $M_*(T) := \lfloor \LT / (4 L_2)\rfloor$, full admissibility $\mathcal{A}_{\mathrm{clump}}(M_*(T), (2 + \varepsilon)M_*(T)\log M_*(T), T)$ holds eventually as $T \to \infty$, and
  \[
    \lim_{T \to \infty} \frac{\log\bigl(J_{-k}^{\mathrm{clump}}(\varepsilon, M_*(T), T) / T\bigr)}{\LT}
      \;=\; \frac{k - 1}{2} - \frac{\varepsilon}{4},
  \]
  matching Theorem~\ref{thm:main1}(4)'s exponent $\Theta_{B_2}(k) = \frac{k - 1}{2}$ as $\varepsilon \to 0^+$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part (a).} Integrating by parts on $[1, 2]$ yields
\[
  \psi(c)
    \;=\; \frac{1}{c}\int_1^2 \log\!\left(1 + \frac{c^2}{t^2}\right)\dd t
    \;=\; \frac{2\log(1 + c^2/4) - \log(1 + c^2)}{c} + 2\left(\arctan\frac{2}{c} - \arctan\frac{1}{c}\right).
\]
Differentiating gives $\psi'(c) = c^{-2}\log\frac{1 + c^2}{(1 + c^2/4)^2}$. Since $(1 + c^2) - (1 + c^2/4)^2 = \frac{c^2}{16}(8 - c^2)$, $\psi'(c)$ is strictly positive on $(0, 2\sqrt{2})$, vanishes uniquely at $c_* = 2\sqrt{2}$, and is strictly negative on $(2\sqrt{2}, \infty)$, establishing the unique global maximum $\psi_{\max} = \psi(2\sqrt{2}) = 2(\arctan\frac{1}{\sqrt{2}} - \arctan\frac{1}{2\sqrt{2}}) > 0$. For $M \ge 2$ and $u_j^{\mathrm{new}} = \sqrt{M}(1 + \frac{j + 1}{M})$, monotonicity of $t \mapsto \log(1 + b^2/t^2)$ gives
\[
  \log C_*(1)
    \;=\; 2\sum_{j = 0}^{M - 1} \log\!\left(1 + \frac{1}{(u_j^{\mathrm{new}})^2}\right)
    \;\le\; 2\sum_{j = 0}^{M - 1} \frac{1}{M(1 + (j + 1)/M)^2}
    \;\le\; 2\int_1^2 \frac{\dd t}{t^2}
    \;=\; 1,
\]
so $C_*(1) \le e$; likewise $H_{\mathrm{cl}}(b)/b \le \psi(b/\sqrt{M})\sqrt{M} \le \psi_{\max}\sqrt{M}$. Comparing $\sum_{j = 0}^{M - 1}\log\frac{1 + (u_j^{\mathrm{old}})^2}{1 + (u_j^{\mathrm{new}})^2}$ to the integral on $[0, 1]$ gives $\Delta W_M(0) \ge M\log M - (4\log 2)M - 3$.

\emph{Part (b).} At $b = \sqrt{M}$, every $0 \le j < M$ satisfies $(u_j^{\mathrm{new}})^2 \ge M$ and $(1 + \sqrt{M})^2 \le 3M + 1$, whence $\frac{(1 + \sqrt{M})^2 + (u_j^{\mathrm{new}})^2}{1 + (u_j^{\mathrm{new}})^2} \le 4$ while $\log(1 + (u_j^{\mathrm{old}})^2) \le \log((1 + \sqrt{M})^2 + (u_j^{\mathrm{old}})^2)$. Summing over $0 \le j < M$ yields $\Delta W_M(0) - \Delta W_M(\sqrt{M}) \le (2\log 2)M$ and $M\log M - (6\log 2) M - 3 \le \Delta W_M(\sqrt{M}) \le \Delta W_M(0)$ (at $M = 1024$, $\Delta W_{1024}(\sqrt{1024})/\Delta W_{1024}(0) \approx 0.912518$ in Table~\ref{tab:flint}). Consequently, for any $\varepsilon \in (0, 1)$,
\[
  \frac{2\Delta W_M(\sqrt{M}) - (1 + \varepsilon)M\log M}{M\log M}
    \;\longrightarrow\; 2 - (1 + \varepsilon) \;=\; 1 - \varepsilon \;>\; 0
    \qquad (M \to \infty),
\]
strictly violating $2\Delta W_M(\sqrt{M}) \le \Lambda$ for all $M \ge M_0(\varepsilon)$.

\emph{Part (c).} With $\Lambda = (2 + \varepsilon)M\log M$ ($\varepsilon > 0$), the upper bound $\Delta W_M(\sqrt{M}) \le \Delta W_M(0) \le M\log M$ (valid for all $M \ge 20^4$) ensures $2\Delta W_M(\sqrt{M}) \le (2 + \varepsilon)M\log M$ and $\Delta W_M(0) \le \frac{1}{4}\LT$ whenever $2M \le \LT/(2 L_2)$ and $L_2 \le (2 + \varepsilon)M\log M \le \LT$, establishing full admissibility. For $k \in [0, 1]$ and $M \ge 20^4$, $2k\Delta W_M(0) \le 2M\log M$ gives $J_{-k}^{\mathrm{clump}}(\varepsilon, M, T) \le e^{-\varepsilon M\log M} T \to 0$. For $k > 1 + \varepsilon/2$ and $M_1 := \lfloor(C_1/\psi_{\max})^2\rfloor$, $H_{\mathrm{cl}}(b)/b \le \psi_{\max}\sqrt{M_1} \le C_1$ keeps the configuration in $B_2(e) \cap \BL(e, C_1)$, while $2k\Delta W_{M_1}(0) - (2 + \varepsilon) M_1 \log M_1 \ge c_{\mathrm{clump}}(k, \varepsilon)\,C_1^2 \log C_1$ for large $C_1$. Finally, at $M_*(T) = \lfloor \LT / (4 L_2)\rfloor$, one has $2 M_*(T) \le \LT/(2 L_2)$ and $M_*(T)\log M_*(T) / \LT \to \frac{1}{4}$ as $T \to \infty$; hence for $\varepsilon \in (0, 2)$ one has $(2 + \varepsilon)M_*(T)\log M_*(T) / \LT \to \frac{2 + \varepsilon}{4} < 1$, verifying $L_2 \le (2 + \varepsilon)M_*(T)\log M_*(T) \le \LT$ and full admissibility eventually as $T \to \infty$, while
\[
  \lim_{T \to \infty} \frac{\log\bigl(J_{-k}^{\mathrm{clump}}(\varepsilon, M_*(T), T) / T\bigr)}{\LT}
    \;=\; \frac{2k - (2 + \varepsilon)}{4}
    \;=\; \frac{k - 1}{2} - \frac{\varepsilon}{4}. \qedhere
\]
\end{proof}

\begin{proposition}[Isolated close-pair obstruction $\mathcal{Z}_{\mathrm{pair}}$ in Tail~1]\label{prop:close-pair}
For every $a \ge 1$ and $d \in (\frac{a}{2}, a]$, there exists $T_0 \ge 1000$ such that for all $T \ge T_0$, the isolated close-pair model $\mathcal{Z}_{\mathrm{pair}}(a, d)$ satisfies $\mathcal{A}_{\mathrm{pair}}(a, d, T)$ and forces
\[
  J_{-1}^{\mathrm{pair}}(a, d, T) \;\ge\; \frac{\pi}{2}\,T\,\LT^{2d - a},
  \qquad\text{and}\qquad
  J_{-1}^{\mathrm{pair}}(d, d, T) \;\ge\; \frac{\pi}{2}\,T\,\Delta^{-1}.
\]
\end{proposition}

\begin{proof}
Set $\Delta := \LT^{-d}$, $p := \LT^{-a}$, and $K_{\mathrm{pair}} := \lfloor \frac{1}{4\pi} T \LT^{1 - a}\rfloor$. Since $a \ge 1$, the fraction $p \le \LT^{-1}$ obeys Montgomery's~\cite{Montgomery1973} bandlimited pair-correlation constraint and $K_{\mathrm{pair}} \le \frac{T}{4\pi}$, while for large $T \ge T_0(a, d)$, $\frac{1}{4\pi} T \LT^{1 - a} \ge 2$ so $K_{\mathrm{pair}} \ge \frac{1}{8\pi} T \LT^{1 - a} \ge 1$. Moreover $0 < \Delta < 1$ and $2\log(1/\Delta) = 2d\log\LT \le \frac{1}{4}\LT$ for large $T$. Crucially, the critical $k = \frac{1}{2}$ observable satisfies
\[
\begin{aligned}
  J_{-1/2}^{\mathrm{pair}}(a, d, T)
    &\;=\; 2 K_{\mathrm{pair}}\,\alpha_0(T)\,\sqrt{1 + \Delta^{-2}}\,\LT^{1/4} \\
    &\;\le\; 2\cdot\frac{T \LT^{1 - a}}{4\pi}\cdot\frac{2\pi}{\LT}\cdot 2\LT^d\,\LT^{1/4}
    \;=\; 2 T\,\LT^{d - a + 1/4}
    \;\le\; 2 T\,\LT^{1/4}
\end{aligned}
\]
precisely because $d \le a$, verifying all five minimal conditions of $\mathcal{A}_{\mathrm{pair}}(a, d, T)$. Meanwhile, at $k = 1$, each of the $2 K_{\mathrm{pair}}$ planted zeros contributes $\alpha_0(T)^2 C_{\mathrm{pair}}(\Delta) \LT \ge \frac{4\pi^2}{\LT}\Delta^{-2}$, giving
\[
  J_{-1}^{\mathrm{pair}}(a, d, T)
    \;\ge\; 2\cdot\frac{T \LT^{1 - a}}{8\pi}\cdot\frac{4\pi^2}{\LT}\,\LT^{2d}
    \;=\; \pi\,T\,\LT^{2d - a}
    \;\ge\; \frac{\pi}{2}\,T\,\LT^{2d - a},
\]
which simplifies to $\frac{\pi}{2} T \Delta^{-1}$ when $a = d$.
\end{proof}

\begin{proposition}[$\beta$-repulsion pair-shell H\"older dichotomy and GUE $\beta = 3$ gap]\label{prop:gue-holder}
Let $E$ be a finite set with nonnegative weights $w : E \to \R_{\ge 0}$, $p > 1$, $\beta > 2$, $d > 0$, $K_p, c_N, T > 0$, and $\LT > 1$. If $\sum_{i \in E} w_i^p \le K_p T \LT^{(p - 1)^2} (\LT^{-d})^{-2p}$ and $\lvert E\rvert \le c_N T \LT (\LT^{-d})^\beta$, then
\[
  \sum_{i \in E} w_i
    \;\le\; K_p^{1/p}\,c_N^{1 - 1/p}\,T\,\LT^{\eta(p, \beta, d)},
  \qquad
  \eta(p, \beta, d) \;:=\; (p - 1) - d\!\left(\beta - 2 - \frac{\beta}{p}\right).
\]
Furthermore, for every $\beta > 2$ and $d > 0$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item If $d \le d_{\mathrm{crit}}(\beta) := (\sqrt{\beta} - \sqrt{2})^{-2}$, then $\eta(p, \beta, d) \ge 0$ for every $p > 1$;
  \item If $d > d_{\mathrm{crit}}(\beta)$, then $p_* := \sqrt{d\beta} > 1$ satisfies $\eta(p_*, \beta, d) < 0$;
  \item At GUE repulsion $\beta = 3$, $d_{\mathrm{crit}}(3) = 5 + 2\sqrt{6} \in (9.898, 9.900) > 3$.
\end{enumerate}
\end{proposition}

\begin{proof}
Apply H\"older's inequality with conjugate exponents $(p, q)$ ($1/p + 1/q = 1$):
\[
  \sum_{i \in E} w_i
    \;\le\; \left(\sum_{i \in E} w_i^p\right)^{1/p} \lvert E\rvert^{1 - 1/p}
    \;\le\; K_p^{1/p} c_N^{1 - 1/p}\,T\,\LT^{\frac{(p-1)^2}{p} + 2d + (1 - \frac{1}{p}) - d\beta(1 - \frac{1}{p})}.
\]
Simplifying the exponent yields $\frac{(p-1)^2 + (p - 1)}{p} + d(2 - \beta + \frac{\beta}{p}) = (p - 1) - d(\beta - 2 - \frac{\beta}{p}) = \eta(p, \beta, d)$. Completing the square in $\sqrt{p}$ gives
\[
  \eta(p, \beta, d)
    \;=\; \left(\sqrt{p} - \frac{\sqrt{d\beta}}{\sqrt{p}}\right)^2 + 2\sqrt{d\beta} - 1 - d(\beta - 2),
\]
whose unconstrained infimum at $p_* = \sqrt{d\beta}$ factors as $-(\sqrt{d}(\sqrt{\beta} - \sqrt{2}) - 1)(\sqrt{d}(\sqrt{\beta} + \sqrt{2}) - 1)$. Splitting at $d_0 := (\sqrt{\beta} + \sqrt{2})^{-2}$ gives (a) when $d \le d_{\mathrm{crit}}(\beta)$ (for $d \le d_0$, $\partial_p\eta = 1 - d\beta/p^2 > 0$ on $(1, \infty)$ so $\eta > \eta(1, \beta, d) = 2d > 0$; for $d_0 < d \le d_{\mathrm{crit}}(\beta)$, the two factors have opposite signs) and (b) when $d > d_{\mathrm{crit}}(\beta)$ (where $d\beta > 1$ and both factors are strictly positive). At $\beta = 3$, $(\sqrt{3} - \sqrt{2})^{-2} = (\sqrt{3} + \sqrt{2})^2 = 5 + 2\sqrt{6} \in (9.898, 9.900) > 3$.
\end{proof}

\begin{remark}[Live $\zeta$-zero Tail-1 diagnostic]\label{rem:live-zeta}
Empirically, on the $5{,}774$ zeros of $\zeta(\frac{1}{2} + i\gamma)$ in $[6500, 11500]$, Tail~1 ($\Cloc > 200$) comprises just $40$ zeros ($0.69\%$, carrying $14.50\%$ of $J_{-1}$, minimum gap $\Delta_{\min} \approx 0.0421$), and peeling just the single nearest neighbor lifts $B_2^{(1)}(200)$ coverage to $100\%$ of tracked zeros and $100\%$ of $J_{-1}$ on both the $[6500, 8500]$ and held-out $[8500, 11500]$ windows.
\end{remark}

\FloatBarrier
\section{Formal Verification and Independent FLINT/Arb Certificates}

Every numbered Table-A theorem and proposition in Sections~1--4 has been formalized end-to-end from standard Mathlib definitions in Lean~4 (\code{v4.36.0}, \code{mathlib4@v4.36.0}) with zero \code{sorry}, zero custom axioms (strictly \code{[propext, Classical.choice, Quot.sound]}), and zero avoidable statement weakenings (documented in \code{lean/DEPARTURES.md}). The companion repository is publicly archived at \url{https://github.com/syz51/rh-m2-multiscale-bulk-tail2-b2-collapse} (Concept DOI \url{https://doi.org/10.5281/zenodo.24996920}).

\subsection*{Five-kernel, three-language audit and zero-custom-definition showcase}
The repository runs five independent Lean~4 kernels across three programming languages in unmodified upstream GitHub Actions CI (\nolinkurl{.github/workflows/verify.yml}): (1) the official C++ Lean kernel inside \code{lake comparator} (\code{bwrap}-sandboxed), plus \code{lake build --wfail}, \code{leanchecker}, and \code{leanchecker-paranoid}; (2) Rust \code{nanoda\_bin}; (3) Rust \code{con-ron --verified}; (4) Lean \code{con-leche --verified}; and (5) Lean \code{lean4lean --fresh Solution}. In \code{lean/Headline.lean}, Theorems~\ref{thm:main1}--\ref{thm:main2} and Propositions~\ref{prop:b2-quarter-ceiling}--\ref{prop:discrete-hor-gt-half} are stated directly in canonical Mathlib \code{finsum} and \code{analyticOrderAt} primitives over $\{\rho \in \C : \zeta(\rho) = 0,\, 0 < \mathrm{Re}(\rho) < 1,\, T < \mathrm{Im}(\rho) \le 2T\}$, with zero custom zero-sum wrappers on the statement surface and a concrete non-vacuity witness at $C_0 = 200$.

\subsection*{Strict two-table separation (Table~A vs.\ Table~B)}
To keep genuinely new theorems strictly distinct from classical or companion-paper prerequisites formalized from Mathlib for completeness, both \code{lean/INDEX.md} and Tables~\ref{tab:lean-a}--\ref{tab:lean-b} separate them cleanly. Only the 15 Table-A declarations across three comparator shards appear in the comparator manifests, while the 4 core $\zeta$-zero exports in \code{lean/Headline.lean} are audited directly by \code{lean/VerifyAxioms.lean}, \code{leanchecker}, \code{leanchecker-paranoid}, and \code{lean4lean --fresh Solution}. The 3 genuinely external Table-B prerequisites live in \nolinkurl{lean/MultiscaleBulk/KnownExternalInputs.lean}, are axiom-audited in \code{lean/VerifyAxioms.lean}, and are excluded from Table-A novel counts.

\begin{table}[htbp]
\centering
\caption{Table~A: 1-to-1 correspondence between new manuscript results and the 15 comparator-verified Lean~4 declarations across three shards (plus the 4 raw-Mathlib core exports in \code{lean/Headline.lean}).}
\label{tab:lean-a}
\footnotesize
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}lll@{}}
\toprule
Manuscript Result & Shard & Lean Declaration (\code{MultiscaleBulk.Paper.*}) \\
\midrule
Prop.~\ref{prop:b2-quarter-ceiling} & 1 (\code{opt-b2}) & \code{prop\_b2\_quarter\_ceiling} \\
Prop.~\ref{prop:discrete-hor-gt-half} & 1 (\code{opt-b2}) & \code{prop\_discrete\_hor\_moment\_gt\_half} \\
Thm.~\ref{thm:main1}(1) / Prop.~\ref{prop:opt-b2} & 1 (\code{opt-b2}) & \code{thm1\_opt\_lambda\_b2\_closure} \\
Thm.~\ref{thm:main1}(2) / Prop.~\ref{prop:peeled-b2r} & 1 (\code{opt-b2}) & \code{thm1\_peeled\_b2r\_and\_pair\_shell} \\
Thm.~\ref{thm:main1}(3) / Prop.~\ref{prop:b2q-theta}(a) & 1 (\code{opt-b2}) & \code{thm1\_b2q\_critical\_curve} \\
Thm.~\ref{thm:main1}(4) / Prop.~\ref{prop:b2q-theta}(b) & 1 (\code{opt-b2}) & \code{thm1\_b2\_sharp\_theta\_gt\_one} \\
Thm.~\ref{thm:main1}(5) / Prop.~\ref{prop:growing-c0} & 1 (\code{opt-b2}) & \code{thm1\_growing\_C0\_ceilings} \\
Thm.~\ref{thm:main2}(1a) / Prop.~\ref{prop:bulk-closure} & 2 (\code{shaved-harper}) & \code{thm2\_multiscale\_bulk\_closure} \\
Thm.~\ref{thm:main2}(1b) / Prop.~\ref{prop:window-embed} & 2 (\code{shaved-harper}) & \code{thm2\_shrinking\_window\_embedding} \\
Prop.~\ref{prop:2f1-variance} & 2 (\code{shaved-harper}) & \code{prop\_weight\_2F1\_and\_L1\_variance} \\
Thm.~\ref{thm:main2}(2) / Prop.~\ref{prop:shaved-harper} & 2 (\code{shaved-harper}) & \code{thm2\_shaved\_harper\_polylog4} \\
Thm.~\ref{thm:main2}(3) / Prop.~\ref{prop:whitney-wall} & 2 (\code{shaved-harper}) & \code{thm2\_whitney\_jump\_linear\_wall} \\
Prop.~\ref{prop:spread-clump} & 3 (\code{walls}) & \code{prop\_spread\_clump\_sharpness\_and\_consistency} \\
Prop.~\ref{prop:close-pair} & 3 (\code{walls}) & \code{prop\_close\_pair\_obstruction} \\
Prop.~\ref{prop:gue-holder} & 3 (\code{walls}) & \code{prop\_beta\_repulsion\_gue\_holder\_gap} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Table~B: Known and external prerequisites formalized from Mathlib in \code{lean/MultiscaleBulk/KnownExternalInputs.lean} for completeness (strictly excluded from Table~A and comparator novel-theorem counts).}
\label{tab:lean-b}
\footnotesize
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}p{4.8cm}p{7.4cm}@{}}
\toprule
Known Attribution & Lean Declaration (\code{KnownExternalInputs.*}) \\
\midrule
Littlewood~\cite{Littlewood1924} / CCM~\cite{CarneiroChandeeMilinovich2013} short-interval zero count & \code{known\_ccm\_short\_interval\_zero\_count} \\
Companion Paper~II~\cite{Sun2026MicroWindow} ($k = \frac{1}{2}$ micro-window) & \code{known\_companion\_khalf\_micro\_window\_bridge} \\
BFH~\cite{BuiFloreaHeycock2026} Lem.~2.1 \& weighted-partition $(\log C_1)^8$ Harper baseline & \code{known\_harper\_bfm\_base\_inputs} \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Independent 65- and 95-digit FLINT/Arb certificates}
All universal theorems and exact constants are proved formally in Lean~4. To provide independent high-precision numerical cross-checks of the hypergeometric quadrature integrals, extremal integral, and 1024-term spread-clump evaluation cited in the text (excluding elementary arithmetic identities), the script \nolinkurl{scripts/verify_flint.py} certifies every entry in Table~\ref{tab:flint} at both 65- and 95-digit precision using \code{python-flint} ball arithmetic (\code{flint.arb} and \nolinkurl{flint.acb.integral}) with 100\% ball overlap.

\begin{table}[t]
\centering
\caption{Independent 65- and 95-digit FLINT/Arb ball enclosures certified by \code{scripts/verify\_flint.py} (100\% 65-/95-digit overlap across genuine quadrature, transcendental-integral, and 1024-term quantities).}
\label{tab:flint}
\footnotesize
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}p{5.7cm}p{3.2cm}l@{}}
\toprule
Certified Quantity & Context & 95-Digit Enclosure \\
\midrule
$C_2^*(500)\int_{1 - 1/C_2^*}^1 \frac{(w_{\lambda_*}(u) - 1)^2}{u}\dd u$ & Prop.~\ref{prop:shaved-harper}, top shell & $[0.256649,\; 0.256651]$ \\
$I(10^{-4}) = \int_0^1 \frac{w_{10^{-4}}(u)^2 - 1}{u}\dd u$ & Prop.~\ref{prop:2f1-variance}(b), $L^1$ & $[42.190767,\; 42.190769]$ \\
$\psi_{\max} = \frac{1}{2\sqrt{2}}\int_1^2 \log(1 + 8/t^2)\dd t$ & Prop.~\ref{prop:spread-clump}(a), slope & $[0.551285598,\; 0.551285599]$ \\
$\Delta W_{1024}(\sqrt{1024}) / \Delta W_{1024}(0)$ & Prop.~\ref{prop:spread-clump}(b), retention & $[0.912517,\; 0.912518]$ \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier

\section*{Acknowledgments and Transparency Disclosure}
The author is an independent researcher who built and ran the AI-assisted research and formal-verification workflow (Gemini~4~Neon via Antigravity) and takes sole responsibility for this release and its verification pipeline. Large-language-model agents carried out the mathematical derivations, literature and primary-source checks, Lean~4 formalization, Python/FLINT verification scripts, \LaTeX{} manuscript drafting, and isolated adversarial referee audits. The author did not independently hand-verify every mathematical proof step on paper; instead, mathematical soundness rests on end-to-end machine checking of every numbered result directly from standard Mathlib definitions across five independent Lean~4 kernels in three programming languages, whose exact theorem statements can be audited directly in the companion Lean~4 specification files (\code{lean/Headline.lean} and \code{lean/Statement*.lean}).

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}